\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,geometry,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!45!black,citecolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Fusion categories generated by a two-dimensional simple object X with <X tensor X*> = C\_ad},pdfauthor={Kai Wang, Jingcheng Dong, and Libin Li}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathcal E}
\newcommand{\one}{\mathbf 1}

\newcommand{\gen}[1]{\langle #1\rangle}
\DeclareMathOperator{\FPdim}{FPdim}
\newcommand{\Simples}{\mathcal O}
\DeclareMathOperator{\BrPic}{BrPic}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Bimod}{Bimod}
\newcommand{\pt}{\mathrm{pt}}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Vect}{Vec}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\bbC}{\mathbb C}
\newcommand{\tD}{\widetilde D}
\newcommand{\tE}{\widetilde E}
\newcommand{\Fcat}{\mathcal F}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\title[Two-dimensional generators and the adjoint subcategory]{Fusion categories generated by a two-dimensional\\ simple object $X$ with $\gen{X\otimes X^*}=\C_{\ad}$}
\author{Kai Wang, Jingcheng Dong, and Libin Li}
\dedicatory{\upshape\emph This paper extends the earlier work of Wang, Dong and Li~\cite{WDL}.\\
	The manuscript was generated by AI and is currently under human review.}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We classify, up to tensor equivalence, complex fusion categories generated by a simple object $X$ of Frobenius--Perron dimension two such that $X\otimes X^*$ generates the adjoint subcategory. The universal grading is cyclic. The rooted bipartite graph of right tensor multiplication by $X$ from the neutral component to the component of $X$ is an affine Dynkin diagram of type $D$ or $E$. In type $D$ we give a finite parametrization for each diagram and grading order. In type $E$ we count the equivalence classes for each grading order. Every category on the list is integral and weakly group-theoretical. The nonsolvable categories are precisely those of type $\widetilde E_8$, and all of them are group-theoretical.
\end{abstract}

\maketitle
\section{Introduction}
At the 2012 American Institute of Mathematics workshop \emph{Classifying fusion categories}, Noah Snyder asked which fusion categories are generated by a non-self-dual object of Frobenius--Perron dimension at most two, and whether those generated at dimension two must be group-theoretical \cite[Problem~5.2 in the online list, Problem~9.23 in the workshop notes]{AIM}. The dimension-twelve examples of Jordan and Larson \cite{JL} give a negative answer to the group-theoretical question. They also satisfy the adjoint generation condition studied here (Lemma~\ref{jl}).

Let $\C$ be a fusion category over $\bbC$. For an object $Y$ write $\gen{Y}$ for the fusion subcategory it generates. The adjoint subcategory $\C_{\ad}$ is generated by the objects $Y\otimes Y^*$ as $Y$ runs through all simple objects. We classify those $\C$ that admit a simple object $X$ of Frobenius--Perron dimension two such that $\C=\gen{X}$ and
\begin{equation}\label{hyp}
                        \gen{X\otimes X^*}=\C_{\ad}.
\end{equation}
For non-self-dual $X$, this addresses the dimension-two part of Snyder's question under \eqref{hyp}. Condition~\eqref{hyp} holds automatically if $X$ is self-dual or if the Grothendieck ring of $\C$ is commutative. In particular, it holds for braided fusion categories with such a generator.

Wang, Dong and Li~\cite{WDL} classified fusion categories generated by a self-dual simple object of Frobenius--Perron dimension two up to Grothendieck equivalence. For both self-dual and non-self-dual generators satisfying \eqref{hyp}, we classify the categories up to $\bbC$-linear tensor equivalence. An equivalence need not preserve the chosen generator or any braiding.

For generators of dimension less than two, a theorem of Morrison and Snyder, recorded in \cite[Theorem~2.13]{EM}, relates \eqref{hyp} to cyclic extensions of adjoint $ADE$ categories. At dimension two the relevant graphs are affine Dynkin diagrams. They occur in the classification of subfactors of index four \cite[Sec.~3.2]{JMS}. Related polyhedral groups arise in the work of Bichon and Natale on two-dimensional comodules of semisimple Hopf algebras \cite[Theorem~1.1]{BN}. We allow arbitrary associators.

The role of \eqref{hyp} can be seen in the universal grading. Write $\D=\C_{\ad}$ for its neutral component, $U_{\C}$ for the grading group, $m=|U_{\C}|$ and $C_m=\mathbb Z/m\mathbb Z$. The degree of $X$ generates $U_{\C}$. Two steps in the bipartite graph of right tensor multiplication by $X$, starting on the neutral side, amount to multiplication by $X\otimes X^*$. Thus \eqref{hyp} makes every simple of $\D$ accessible from the tensor unit. The even part therefore coincides with $\D$. To reconstruct $\C$ we need to determine this even part as a tensor category and classify its cyclic extensions.

The extension problem has a concrete formulation. A simple object $x$ of generating degree has internal endomorphism object $xx^*$ in the neutral component. Its dimension and the subcategory it generates can be read from the left module structure of that component. Theorem~\ref{eno} uses these two tests to select the bimodules that can occur. We then determine the equivalences among the resulting extensions.

\begin{theorem}\label{main}
A complex fusion category admits a simple tensor generator $X$ of dimension two satisfying \eqref{hyp} if and only if it belongs to one of the following families. The last column gives the classification up to tensor equivalence, with no chosen generator.
\begin{center}
\begin{tabular}{@{}llcl@{}}
\toprule
Family & Rooted graph & $\FPdim(\D)$ & Parameters\\
\midrule
Dihedral     & $\tD_{r+2}$, $r\ge2$ & $2r$ & Theorem~\ref{complete-solv}\\
Tetrahedral  & $\tE_6$ & $12$ & Theorem~\ref{solv-exceptional}\\
Octahedral   & $\tE_7$ & $24$ & Theorem~\ref{solv-exceptional}\\
Icosahedral  & $\tE_8$ & $60$ & Theorem~\ref{ico}\\
\bottomrule
\end{tabular}
\end{center}
The families are disjoint. Every category on the list is integral and weakly group-theoretical, with cyclic universal grading group. The first three families are solvable. The icosahedral categories are nonsolvable and group-theoretical.
\end{theorem}

For a fixed diagram $\tD_{r+2}$ and grading order $m$, the dihedral parameters form a finite set with an explicit equivalence test. When $r=3$ or $r\ge5$, the data consist of a finite group, a distinguished reflection subgroup and a third cohomology class. At $r=2,4$, the choice of a pointed Morita partner requires additional care. We give separate tests for these two diagrams. In the tetrahedral, octahedral and icosahedral families the adjoint subcategories are equivalent to $\Rep(A_4)$, $\Rep(S_4)$ and $\Rep(A_5)$, respectively. The counts in these three families can be expressed in terms of a single arithmetic function.

Let $\mathsf U(m)=(\mathbb Z/m)^\times$ and $\mathsf U(m)^2=\{u^2:u\in\mathsf U(m)\}$. Write $\mathcal Q(m)$ for the orbits of $a\in\mathbb Z/m$ under $a\mapsto u^2a$ and $S(m)=|\mathcal Q(m)|$, with $S(1)=1$.

\begin{corollary}\label{counts}
For the categories of Theorem~\ref{main}, put $e_p=1$ if $p\mid m$ and $e_p=0$ otherwise. The numbers of tensor-equivalence classes in the three exceptional families are
\[
\begin{array}{c|c}
\D & \text{number for the given }m\\ \hline
\Rep(A_4) & 2(e_2+e_3+e_2e_3)S(m)\\
\Rep(S_4) & (2e_2+e_3+e_2e_3)S(m)\\
\Rep(A_5) & 2e_2S(m).
\end{array}
\]
\end{corollary}
For example, when $m=3$, there are six tetrahedral and three octahedral classes. The six tetrahedral categories realize two fusion rings, each with three categorifications (Corollary~\ref{cor:tetra36}).

A central issue in the proof is that the same category can arise from several choices of extension data. An equivalence can act on $\D$ and relabel the cyclic grading. Even when both are fixed, equivalences on the individual components can identify scalar twists. Theorem~\ref{triality} computes such an identification in type $\tD_4$. In the exceptional families we choose extensions on which the required changes of grading lift, and the action $a\mapsto u^2a$ accounts for the remaining identifications of scalar parameters.

Section~\ref{sec:fil} gives a test for \eqref{hyp}. Section~\ref{sec:graph} determines the rooted graph and the adjoint subcategory. Section~\ref{sec:extensions} characterizes the cyclic extensions that admit the required generator. Section~\ref{sec:poly} treats the tetrahedral and octahedral families. Section~\ref{sec:dihedral} classifies the dihedral extensions and completes the solvable case. Section~\ref{sec:icos} treats the icosahedral family and concludes the proofs of Theorem~\ref{main} and Corollary~\ref{counts}.

\section{Preliminaries and the adjoint subcategory}\label{sec:fil}

Dimensions of objects and categories are Frobenius--Perron dimensions. We write $\gen{\cdot}$ for generation of fusion subcategories and also for generation of subgroups, as appropriate. We abbreviate $X\otimes Y$ to $XY$.

We follow \cite[Secs.~4.5, 4.14 and~7.8--7.9]{EGNO} for the Grothendieck ring $\Gr(\C)$, the set $\Simples(\C)$ of simple isomorphism classes and the universal grading group $U_{\C}$. We use the same symbol for a simple class and a representative. The group of invertible classes is $\Simples(\C_{\pt})$, where $\C_{\pt}$ is the maximal pointed subcategory. Write $\mathcal Z(\C)$ for the Drinfeld center and abbreviate
\[
        J(\mathcal A)=\Simples(\mathcal Z(\mathcal A)_{\pt})
\]
for any fusion category $\mathcal A$. We call an invertible object of the center a central line. $X^*$ is the left dual with evaluation $X^*\otimes X\to\one$, and $Y\subset Z$ means that $Y$ is a direct summand of $Z$. For $W$ simple, put $[Y:W]=\dim\Hom(W,Y)$ and $N_{UV}^W=[U\otimes V:W]$. We write $\Mod_{\mathcal A}(R)$ for right $R$-modules and $\Bimod_{\mathcal A}(R,S)$ for $R$--$S$ bimodules in $\mathcal A$, omitting $S$ if $S=R$.

We use normalized group cochains with coefficients in $\bbC^\times$ unless otherwise indicated. In $\Vect_G^\omega$ the associator from $(\delta_g\otimes\delta_h)\otimes\delta_k$ to $\delta_g\otimes(\delta_h\otimes\delta_k)$ is multiplication by $\omega(g,h,k)$, as in \cite[(2.19)]{EGNO}. A subgroup multiplication cochain $\mu$ on $H\le G$ thus satisfies
\[
 \mu(g,h)\mu(gh,k)=\omega(g,h,k)\mu(h,k)\mu(g,hk) \quad(g,h,k\in H).
\]
In formulas using the reverse associator \cite{SI}, or the inverse cocycle for our direction \cite[(2.6)]{GelakiGen}, the cocycle parameter of the reference is $\omega^{-1}$. All subgroup algebras below use the displayed multiplication convention.

The next criterion tests \eqref{hyp} using only the first two tensor powers of a proposed generator and their duals.

\begin{proposition}\label{generator-test}
Let $\C=\gen X$ for a simple object $X$ with $\FPdim(X)=2$. Then $\C$ is integral and $U_{\C}$ is cyclic, generated by $\deg X$. Put $A=XX^*$. One has
\begin{equation}\label{two-step}
 \gen A=\C_{\ad}\quad\Longleftrightarrow\quad
 XAX^*\in\gen A .
\end{equation}
In particular, $XX^*\simeq X^*X$ implies \eqref{hyp}.
\end{proposition}
\begin{proof}
The degree of every simple belongs to the subgroup generated by $\deg X$ \cite[Theorem~4.1]{Nat}. By \cite[Sec.~3, pp.~1495--1496]{Nat}, there exists $d\ge1$ such that $\one\subset X^{\otimes d}$. Thus $X^*\subset X^{\otimes(d-1)}$ by rigidity. Replacing duals by this power shows that every simple occurs in a tensor power of $X$. Proposition~1.7 of \cite{GS} puts its dimension in $\mathbb Q(\FPdim X)=\mathbb Q$. Rational algebraic integers are integers.

The object $XAX^*$ has neutral degree, which gives the forward implication in \eqref{two-step}. Conversely, suppose $XAX^*\in\gen A$. Since double duality fixes simple isomorphism classes \cite[Proposition~4.8.1]{EGNO}, we have $A^*\simeq A$. Each simple $b$ of $\gen A$ occurs in some $A^{\otimes j}$ with $j\ge1$, since $\one\subset A$. Inserting $\one\subset X^*X$ between consecutive factors yields
\[
       XbX^*\subset XA^{\otimes j}X^*
                \subset (XAX^*)^{\otimes j}.
\]
By additivity $XYX^*\in\gen A$ for every $Y\in\gen A$. Iterating this operation starting at $\one$ gives $X^{\otimes k}(X^*)^{\otimes k}\in\gen A$ for every $k\ge0$. If $Y$ is simple, choose $k$ with $Y\subset X^{\otimes k}$. Then $YY^*\in\gen A$, proving $\C_{\ad}\subseteq\gen A$. The reverse inclusion follows from simplicity of $X$. Finally, if $XX^*\simeq X^*X$, then $XAX^*\simeq A^{\otimes2}$.
\end{proof}

Throughout the classification we fix a simple tensor generator $X$ of dimension two satisfying \eqref{hyp}. Thus $\D=\C_{\ad}=\gen A$. The object $A=XX^*$ is an algebra with multiplication induced by evaluation on the middle factors $X^*X$. Rigidity gives $\dim\Hom(\one,A)=\dim\operatorname{End}(X)=1$.

We shall use the following observation about a faithful $G$-grading of a fusion category $\mathcal A$. Suppose a fusion subcategory $\mathcal S$ contains $\mathcal A_{1_G}$, the neutral component, and contains a nonzero object $Z$ of degree $g$. For any simple $Y\in\mathcal A_g$, the object $YZ^*$ lies in $\mathcal A_{1_G}$ and $Y\subset(YZ^*)Z$. Consequently
\begin{equation}\label{component-inclusion}
 \mathcal A_{1_G}\subseteq\mathcal S,\quad
 \mathcal A_g\cap\mathcal S\ne0\quad\Longrightarrow\quad \mathcal A_g\subseteq\mathcal S .
\end{equation}

\section{The rooted graph and its even part}\label{sec:graph}

Identify $U_{\C}=C_m$ by taking $\deg X=\bar1$. Its neutral component is $\D$, and $\FPdim(\C)=m\FPdim(\D)$ since the homogeneous components have equal dimension \cite[Theorem~3.5.2]{EGNO}. Consider the bipartite graph of right tensor multiplication by $X$ from $\D$ to $\C_{\bar1}$. The multiplicity of the edge from $a\in\Simples(\D)$ to $b\in\Simples(\C_{\bar1})$ is $N_{aX}^b$. We distinguish the two sets of vertices even if $m=1$. Denote this graph by $\Gamma_X$ and take the left vertex $\one$ as its root.

\begin{theorem}\label{graph}
The graph $\Gamma_X$ is connected. The table lists all possible rooted graph types, and each is realized. Here $G[X]=\{g\in\Simples(\C_{\pt}):gX\simeq X\}$, and the last column lists the dimensions of the simple summands of $A$ with multiplicities.

\begin{center}
\begin{tabular}{lccc}
\toprule
$\Gamma_X$ & $\FPdim(\D)$ & $|G[X]|$ & Summand dimensions of $A$\\
\midrule
$\tD_4$ & $4$ & $4$ & $1,1,1,1$\\
$\tD_{r+2}$, $r\ge3$ & $2r$ & $2$ & $1,1,2$\\
$\tE_6$ & $12$ & $1$ & $1,3$\\
$\tE_7$ & $24$ & $1$ & $1,3$\\
$\tE_8$ & $60$ & $1$ & $1,3$\\
\bottomrule
\end{tabular}
\end{center}

\end{theorem}
\begin{proof}
By rigidity, two-step walks on the left are governed by right multiplication by $A$. The left vertices reached from the unit are the constituents of the powers of $A$, and these give all of $\Simples(\D)$ by \eqref{hyp} and self-duality of $A$. Every right vertex $b$ occurs in $(bX^*)X$ with $bX^*\in\D$. Thus the graph is connected.

On $\Gamma_X$ the dimension vector satisfies the eigenvalue equation with eigenvalue $2$ on both sides. Right multiplication sends the unit to the single simple object $X$ with multiplicity one. Hence the unit is a leaf of $\Gamma_X$ with unique neighbor $X$. Two parallel edges already have norm two on their two endpoints. Strict Perron monotonicity therefore excludes a repeated edge in the graph. The classification of connected graphs of norm two gives the affine $A,D,E$ diagrams \cite[Sec.~3.2]{JMS}. The leaf excludes cycles. The dimension vector and the primitive affine mark vector both have minimum one, so the root has mark one. Such vertices form one diagram-automorphism orbit in each remaining case.

In $\tD_{r+2}$ the marks are one on the four exterior vertices and two on the $r-1$ interior vertices. On the exceptional graphs the root-color dimensions, in increasing order, are $(1,1,1,3)$, $(1,1,2,3,3)$, and $(1,3,3,4,5)$, respectively. The two color classes have equal sums of squared marks, by the two eigenvector equations. The neighbors of $X$ give exactly the summands of $A$. Each invertible summand fixes $X$ on the left with multiplicity one by rigidity. This proves the table. The natural representations of the binary dihedral, tetrahedral, octahedral and icosahedral subgroups of $\mathrm{SU}(2)$ realize these graphs. For each such group $G$, its center acts by scalars on every simple, so $\Rep(G)_{\ad}\subseteq\Rep(G/Z(G))$. The conjugation representation on $\operatorname{End}(X)$ is faithful on this quotient and hence generates its representation category. This proves \eqref{hyp} in these realizations.
\end{proof}

Let $D_{2r}$, $r\ge2$, denote the dihedral group of order $2r$, with generating reflections $s,t$ such that $st$ has order $r$. In $\Vect_{D_{2r}}^\omega$ write $K_s$ for the subgroup algebra on $\gen s$, defined when $[\omega]|_{\gen s}=0$. Its multiplication uses a trivialization of this restriction. Since $H^2(C_2,\bbC^\times)=0$, the algebra is unique up to isomorphism for the given associator.

\begin{samepage}
\begin{theorem}\label{struct}
If $\Gamma_X=\tD_{r+2}$, then $\D$ is tensor equivalent to a bimodule category
\[
  \Bimod_{\Vect_{D_{2r}}^\omega}(K_s),
  \qquad [\omega]|_{\gen s}=[\omega]|_{\gen t}=0 .
\]
For $r=2$ the possibilities are precisely $\Vect_{C_4}$ and $\Vect_{C_2\times C_2}$. For $\Gamma_X=\tE_6,\tE_7,\tE_8$ the adjoint categories are, respectively,
\[
                     \Rep(A_4),\qquad\Rep(S_4),\qquad\Rep(A_5).
\]
\end{theorem}
\end{samepage}

\begin{proof}
First consider a dihedral row. By Theorem~\ref{graph}, choose an involution $g\in G[X]$. The subobject $B=\one\oplus g\subset A$ is a subalgebra. Indeed the map $g\otimes X\to X$ corresponding to the inclusion $g\to A$ is an isomorphism, so the product on $g\otimes g$ is a nonzero map to $\one$. Associativity trivializes the restricted associator and makes $B$ a subgroup algebra on $C_2$ in an appropriate gauge. In particular it is separable.

Pass to $\E=\Bimod_{\D}(B)$ with product $\otimes_B$. The unit is $B$. Give $F=B\otimes B$ the outer actions, and view $A$ as a bimodule by restriction. Each has dimension two in $\E$, since the dimension of the underlying object is divided by $\FPdim(B)$ upon passing to bimodules \cite[Exercise~7.16.9(i)]{EGNO}. Free-bimodule adjunction gives
\[
                 \dim\Hom_{\E}(F,B)=\dim\Hom_{\D}(\one,B)=1 .
\] The unit has multiplicity one in $A$ because the inclusion $B\to A$ is a bimodule map and any bimodule map out of $B$ is determined by its value on the unit. Thus $F=B\oplus s$, $A=B\oplus t$ with $s,t$ nontrivial invertibles in $\E$.

The algebra structures on $F$ and $A$ can be seen in the bicategory of separable algebras and bimodules in $\C$. Take
\[
              P={}_{\one}B_B,\qquad Q={}_BX_{\one},
              \qquad P\otimes_B Q\simeq X .
\]
The action on $Q$ comes from $B\subset XX^*$. Simplicity of $P$ follows from $\operatorname{End}_B(P)\simeq\Hom(\one,B)$, and $Q$ is simple because its underlying object is simple. In the $B$-bimodule category, $P^*P$ is $F$ with its outer actions, while $QQ^*$ is $A$. The multiplication on the latter is induced on $A\otimes_B A$ by the multiplication of $XX^*$, which is balanced for the restricted $B$-actions. Both algebras belong to $\E$.

For $Z=P^*$ or $Q$, the internal end $ZZ^*$ thus has the form $B\oplus u$ with $u$ a nontrivial invertible in $\E$. The inclusion of $u$ corresponds by rigidity to a nonzero map $uZ\to Z$. It is an isomorphism since $Z$ is simple and $u$ is invertible. Composing twice gives an isomorphism $u^2Z\to Z$, so $u^2$ occurs in $ZZ^*$. As $u^2\simeq u$ would imply $u\simeq B$, we have $u^2\simeq B$. Under internal-end adjunction the same composite is the restriction of multiplication to $u\otimes_B u$, so this restriction is nonzero. On $\{B,u\}$ the multiplication maps are consequently isomorphisms between the corresponding simple summands. Their associativity gives a trivialization of the restricted $3$-cocycle. This applies to both $u=s$ and $u=t$.

Every simple $B$-bimodule in $\E$ is a summand of a free bimodule on a power of $A$. In fact, take a simple constituent $V$ of its underlying object. Since $A\simeq A^*$ generates $\D$, some $A^{\otimes j}$ maps nontrivially to $V$. By the free--forgetful adjunction this gives a nonzero map from the corresponding free bimodule to the given simple bimodule. It splits by semisimplicity. The free bimodule $B\otimes A^{\otimes j}\otimes B$ is the alternating product
\[
               F\otimes_B A\otimes_B F\otimes_B\cdots
                        \otimes_B A\otimes_B F
\]
with $j$ copies of $A$. Hence $\E$ is pointed, with group generated by $s,t$. Its order is $2r$ by Morita invariance, so this group is $D_{2r}$, including $D_4=C_2\times C_2$. To return to $\D$, take the generating object $P^*$ in the left $\E$-module category \(\Bimod_{\D}(B,\one)\). Its internal end is $P^*P=F$. Bimodules over $F$ in $\E$ recover $\D$ by double Morita duality \cite[Sec.~7.12]{EGNO}. Under the pointed description of $\E$, $F$ is the subgroup algebra $K_s$.

For $r=2$, $A$ is the sum of the four elements of $G[X]$, so that $\D$ is pointed on $G[X]$. The module category generated by $X$ over this pointed category has rank one, since each $g\in G[X]$ fixes $X$. Choosing isomorphisms $gX\simeq X$, the module pentagon expresses the restricted associator as the coboundary of the resulting multiplication scalars. The two groups of order four both occur, for instance in the Tambara--Yamagami categories for those groups \cite{TY}.

Suppose now that $\Gamma_X$ is exceptional. Let $\M_X=\C_{\bar1}$, the component of degree $\deg X$. Every simple in $\M_X$ is a summand of some $aX$ with $a\in\D$, by the proof of Theorem~\ref{graph}. Thus $\M_X$ is an indecomposable left $\D$-module category generated by $X$. Rigidity identifies $\Hom_{\M_X}(aX,X)$ with $\Hom_{\D}(a,XX^*)$ for $a\in\D$. The resulting identification of the internal end of $X$ with $A=XX^*$ takes composition to the multiplication induced by evaluation.

Internal-end reconstruction \cite[Theorem~7.10.1]{EGNO} gives a $\D$-module equivalence
\[
            \M_X\simeq\Mod_{\D}(A),\qquad X\longmapsto A_A ,
\]
where the target consists of right $A$-modules. Write $M_b$ for the module corresponding to a simple $b$ of $\M_X$. The multiplicity of $b$ in $aX$ can be computed in either direction in a semisimple category. Consequently
\[
                  N_{aX}^b=\dim\Hom_A(a\otimes A,M_b).
\]
Thus $\Gamma_X$ is precisely the rooted induction graph from $\D$ to $\Mod_{\D}(A)$.

The possible dimensions of $\D$ in the exceptional cases are $12,24,60$ by Theorem~\ref{graph}. In the first two dimensions $\D$ is solvable by \cite[Theorem~1.6]{WGT}. In dimension $60$ it is weakly group-theoretical by \cite[Theorem~9.16]{WGT}. Thus $\D$ is weakly group-theoretical in all three cases. Complete unitarity \cite[Theorem~5.20]{GHR} supplies compatible unitary realizations of $\D$ and $\M_X$. In this realization $A$ is the connected $Q$-system of the simple module object $X$ \cite[Appendix~A, Theorem~A.1 and its proof]{NY}, with the module convention reversed. More explicitly, regard a left $\D$-module as a right module over the category with reversed tensor product. The finiteness condition in that theorem holds here because there are only finitely many simples and all multiplicities are finite. Reversing back gives the internal end representing $a\mapsto\Hom(aX,X)$ with the composition just described. Form the unitary bicategory of the two algebras $\one,A$ and their bimodules in this realization of $\D$. Its distinguished $\one$--$A$ bimodule is the regular right module $A_A$, corresponding to $X$ under reconstruction. The sub-bicategory it generates with its dual yields the subfactor planar algebra \cite[Secs.~2.2 and~2.3.2--2.3.3]{JMS}. Its index is $\FPdim(A)=4$. Its principal even part is $\gen A=\D$, its principal graph is the induction graph just computed, and it has finite depth because both sets of simples are finite. For each of the three exceptional rooted diagrams the subfactor planar algebra is unique \cite[Theorem~3.2]{JMS}. We may therefore identify its principal even category with that in the binary polyhedral realization. The even representations there descend to the rotation group, and the faithful rotation representation generates its representation category. This gives $\Rep(A_4)$, $\Rep(S_4)$ and $\Rep(A_5)$ in the stated order.
\end{proof}

Proposition~\ref{dihedral-classes} realizes every cocycle class allowed in the dihedral case.

\section{Cyclic extensions and their generating components}\label{sec:extensions}
We now determine which cyclic extensions of the adjoint categories in Theorem~\ref{struct} admit a generator as in Theorem~\ref{main}. Recall that a fusion category is group-theoretical, weakly group-theoretical, or solvable if it is categorically Morita equivalent to a pointed, nilpotent, or cyclically nilpotent fusion category, respectively \cite{WGT}.

\begin{corollary}\label{solvable}
The category $\C$ is weakly group-theoretical and admits a unitary structure. It is solvable if and only if $\Gamma_X\ne\tE_8$.
\end{corollary}
\begin{proof}
By Theorem~\ref{struct}, $\D$ is Morita equivalent to a pointed category in every case. Since $\C$ is a cyclic extension of $\D$, it is weakly group-theoretical \cite{WGT} and hence unitarizable \cite[Theorem~5.20]{GHR}. The dihedral groups, $A_4$ and $S_4$ are solvable, and solvability is preserved under Morita equivalence and cyclic extensions. In the remaining case $\C$ contains $\Rep(A_5)$, which is nonsolvable, and solvability passes to fusion subcategories \cite[Prop.~4.5]{WGT}.
\end{proof}

For a simple object $x$ of a left $\D$-module category $\M$, write $E_x=\underline{\Hom}_{\D}(x,x)$ for its internal endomorphism object in $\D$. By semisimplicity,
\begin{equation}\label{internal-end}
 E_x\simeq\bigoplus_{a\in\Simples(\D)}
                \dim\Hom_{\M}(a\otimes x,x)\,a .
\end{equation}
Call a finite semisimple indecomposable left $\D$-module category \emph{admissible} if it contains a simple $x$ with $\FPdim(E_x)=4$ and $\gen{E_x}=\D$. An invertible $\D$-bimodule category is indecomposable as a left module category. We call it admissible when its underlying left module category is admissible. A component of a cyclic grading is called a \emph{generating component} if its degree generates the grading group. We allow the trivial cyclic group.

\begin{theorem}\label{eno}
The fusion categories admitting a simple two-dimensional tensor generator satisfying \eqref{hyp} are precisely the faithful cyclic extensions of the categories in Theorem~\ref{struct} with an admissible generating component.
\end{theorem}
\begin{proof}
For a homogeneous simple object $x$ in a graded extension with neutral component $\D$, rigidity gives
\[
                 \Hom(a,xx^*)\simeq\Hom(ax,x)\qquad(a\in\D).
\]
Since $xx^*\in\D$, we have $E_x\simeq xx^*$. In the universal grading of $\C$, the degree of $X$ generates $U_{\C}$ and \eqref{hyp} makes its component admissible. The description of the neutral component follows from Theorem~\ref{struct}.

Conversely, choose a simple $x$ witnessing admissibility and write its degree as $\bar1\in C_m$. The identification above gives $\FPdim(x)=2$ and $\D=\gen{xx^*}\subseteq\gen x$. Each degree $\bar k$, $0\le k<m$, occurs in $\gen x$ via $x^{\otimes k}$, so \eqref{component-inclusion} gives the whole extension. Finally $\gen{xx^*}$ lies in the adjoint subcategory because $x$ is simple, and the reverse inclusion follows because every simple is homogeneous. The given grading has the adjoint subcategory as its neutral component and hence is universal \cite[Corollary~4.14.8]{EGNO}.
\end{proof}

\smallskip
\noindent\emph{Extension data.}
Let $\BrPic(\D)$ be the group of invertible $\D$-bimodule classes under relative Deligne product. Label a generating component by $\bar1$ and take a group homomorphism $c:C_m\to\BrPic(\D)$ with $c(\bar1)$ admissible. For $J=J(\D)$ with its $c$-action, a system of products exists exactly when $O_3(c)=0$ in $H^3(C_m,J)$, and its choices up to equivalence form an $H^2(C_m,J)$-torsor. For each fixed system, $O_4$ vanishes because $H^4(C_m,\bbC^\times)=0$ for the trivial scalar action. The associators modulo scalar coboundaries then form a torsor for $H^3(C_m,\bbC^\times)\simeq C_m$ \cite[Theorems~1.3, 8.4--8.5 and 8.8--8.9]{H}.

\emph{Equivalences.}
A marking identifies the neutral component with $\D$ and the grading group with $C_m$. A marked equivalence preserves the degrees and restricts to a tensor functor monoidally isomorphic to the identity on $\D$. On each remaining component it may use an arbitrary compatible bimodule equivalence. Thus even at fixed markings we must determine the effect of changing the component functors on the scalar torsor.

For unmarked categories we also allow a tensor equivalence of the neutral components and a relabeling of the grading group \cite[Secs.~8--9]{EMG}. These comparisons suffice here because the proof identifies the grading with the universal grading, which every tensor equivalence preserves up to the induced group isomorphism. In particular, a count of scalar twists for fixed products does not by itself count unmarked categories.

Here is the identification used to control component functors. For an invertible $\D$-bimodule category $\M$ there are monoidal equivalences
\[
  \operatorname{Fun}_{\D\text{-}\D}(\M,\M)
    \simeq \operatorname{Fun}_{\D\text{-}\D}(\D,\D)
    \simeq \mathcal Z(\D).
\]
The first tensors on the right with an inverse bimodule category. For the second, evaluation at $\one$ gives an object with a half-braiding by comparing the two module constraints. Conversely, left tensoring by a central object gives the bimodule functor. Thus the identity has only scalar endomorphisms and the autoequivalence classes form $J(\D)$. See also \cite[Sec.~2]{EMG}.

We use repeatedly the action of a regrading $i\mapsto ui$ on scalar twists. The exponential sequence gives $H^3(C_m,\bbC^\times)\simeq H^4(C_m,\mathbb Z)$. The degree-four generator is the square of the degree-two generator, the first Chern class of a faithful character. Thus a regrading multiplies the scalar coordinate by $u^2$ whenever the chosen origin is preserved. The possible effect on the origin itself will be checked in each case.

We use the scalar obstruction for systems of tensorators from \cite[Sec.~7]{EMG}. The following form records how it restricts to subgroups for a fixed choice of component functors.

\begin{lemma}[Coherence for fixed component functors]\label{component-defect}
Let $\mathcal A,\mathcal A'$ be $G$-extensions with identified neutral category $\D$. Fix $\D$-bimodule equivalences $F_g:\mathcal A_g\to\mathcal A'_g$, with $F_1$ the identity. Suppose the two ways of applying $F$ and multiplying a pair of components are isomorphic as bimodule functors on the relative tensor product, compatibly with the unit. There is a class
\[
                         o(F)\in H^3(G,\bbC^\times)
\]
which vanishes precisely when the $F_g$ admit compatible tensor constraints. For each subgroup $S\le G$, its restriction is the obstruction for the same functors in degrees belonging to $S$.
\end{lemma}
\begin{proof}
Choose normalized product isomorphisms for each pair $(g,h)$, using the specified module constraints when either degree is the identity. On three components, insert the associators of $\mathcal A$ and $\mathcal A'$ and compare the two resulting composites of product isomorphisms. The source is equivalent, as a bimodule category, to the invertible component in degree $ghk$, and the functor being compared is a bimodule equivalence. Its bimodule natural automorphisms are scalars because invertibility reduces the question to the identity bimodule functor of $\D$, corresponding to the simple unit of $\mathcal Z(\D)$. Denote the ratio of the composites by $d(g,h,k)$. On four components the two pentagons give $\delta d=1$. Changing the product isomorphism on $(g,h)$ by a scalar changes $d$ by the coboundary of that $2$-cochain, up to the choice of direction of the ratio. Vanishing of the class therefore allows all triple composites to be made equal. Restricting the chosen isomorphisms restricts the same cocycle. Replacing any $F_g$ by a bimodule-isomorphic functor transports the product isomorphisms and gives the same class.
\end{proof}

\smallskip\noindent\emph{Scalar twists and graded equivalence.}
Fix the products and take the identity bimodule functor in every degree. A scalar twist admits a comparison by these functors exactly when its class is zero. This is the scalar comparison in \cite[Theorem~8.9]{H}. For general component functors the obstruction in Lemma~\ref{component-defect} may already be nonzero before the twist. A scalar twist can cancel it. Thus the assertion about graded equivalence following \cite[Remark~4.15]{BGH} needs the fixed-functor qualification when applied to arbitrary graded extensions. In Theorem~\ref{triality} we exhibit a nontrivial scalar twist at $m=6$ that preserves the marked equivalence class. We use \cite[Theorem~4.17]{BGH} below only for the characterization up to twisting and the nongroup-theoretical property.

For the three exceptional bases, respectively, the Brauer--Picard groups are $D_{12}$, $S_3$, and $C_2\times C_2$ by \cite[Sec.~8]{NR}. In these cases, after a suitable tensor identification of the base with the displayed representation category, the degree-one left module is equivalent to the spin sector of the appropriate binary polyhedral group. Indeed the unique rooted standard invariant determines the even category together with its odd left module and generating object. Conversely that left module contains the natural representation, whose internal end is the sum of the trivial representation and the faithful rotation representation. For the dihedral bases one can compute the Brauer--Picard group on the pointed Morita partner. Theorem~\ref{eno} selects the extensions with the required generator.

\section{The tetrahedral and octahedral branches}\label{sec:poly}
We first determine the tetrahedral categories at grading order two. The calculation illustrates why a classification of left module categories must be followed by an analysis of the right action and of changes of marking. We then treat both bases at arbitrary grading order and identify the two fusion rings that occur over $\Rep(A_4)$ at grading order three.

\subsection{The tetrahedral case in dimension twenty-four}
Put $\D=\Rep(A_4)$, and write $\rho$ for its three-dimensional simple object. Its other simples are $\one,\chi,\chi^2$, where $\chi$ has order three. There are two admissible left module categories before one allows tensor autoequivalences of $\D$. Keeping track of both is necessary for the completeness argument.

\begin{lemma}\label{tetra-modules}
Up to module equivalence, the admissible indecomposable left $\Rep(A_4)$-module categories are
\[
 \M=\Rep^{\alpha}(A_4),\qquad
 \mathcal P=\Rep(C_3),
\]
where $[\alpha]$ is the nontrivial Schur multiplier class and the action on $\mathcal P$ is restriction to a subgroup of order three. Both admit invertible bimodule structures. If $K\subset\BrPic(\D)$ denotes the subgroup with regular underlying left module, then
\[
 \BrPic(\D)\simeq D_{12},\qquad K\simeq C_2^2,
\]
and the admissible bimodule classes are exactly $\BrPic(\D)\setminus K$. The admissible involutions form two orbits under conjugation by $K$.
\end{lemma}
\begin{proof}
An indecomposable $\Rep(A_4)$-module category is specified by a subgroup $H\le A_4$ and a class $[\beta]\in H^2(H,\bbC^\times)$, up to conjugacy. The module category consists of $\beta$-projective representations of $H$, with the restriction action of $\Rep(A_4)$ \cite[Example~7.4.9, Exercise~7.4.11, Remark~7.4.12 and Corollary~7.12.20]{EGNO}. For a simple projective representation $v$, internal-end adjunction and Frobenius reciprocity give
\[
 E_v\simeq\operatorname{Ind}_{H}^{A_4}(v\otimes v^*),
 \qquad \FPdim(E_v)=[A_4:H](\dim v)^2.
\]
Dimension four therefore forces either $H=A_4$ and $\dim v=2$, or $|H|=3$ and $\dim v=1$. The ordinary representation category of $A_4$ has no two-dimensional simple, whereas $H^2(A_4,\bbC^\times)=C_2$ \cite[Sec.~8.3]{NR}. The nontrivial class gives the three two-dimensional spin representations of the binary tetrahedral group. The subgroups of order three are conjugate and have trivial Schur multiplier. These are the two listed left module categories. In both, the internal end of every simple is $\one\oplus\rho$, which generates $\D$.

The spin module $\M$ admits an invertible bimodule structure as the odd component of the parity grading of $\Rep(\mathrm{SL}_2(\mathbb F_3))$. A tensor autoequivalence of $\D$ transports $\M$ to $\mathcal P$. The internal-end algebras of a spin representation and of the trivial $C_3$-representation are, respectively, its matrix algebra and $\operatorname{Fun}(A_4/C_3)$. Each has underlying object $\one\oplus\rho$ and rooted induction graph $\tE_6$. For the second algebra, this follows directly from
\[
 \rho|_{C_3}=\one\oplus\psi\oplus\psi^2,
 \qquad \chi|_{C_3}=\psi
\]
after choosing a generator $\psi$ of the character group. The first is the binary tetrahedral realization. Uniqueness of the rooted index-four standard invariant \cite[Theorem~3.2]{JMS}, applied as in the proof of Theorem~\ref{struct}, gives a tensor equivalence of the even categories taking one algebra to the other. Internal-end reconstruction then identifies their module categories. In particular, $\mathcal P$ admits an invertible bimodule structure.

By \cite[Sec.~8.3]{NR} and Morita invariance, $B:=\BrPic(\D)$ is dihedral of order twelve. Fix an invertible bimodule of class $b$. Its right action identifies $\D^{\mathrm{rev}}$ with the category of left module endofunctors. Any other invertible right action on the same left module differs by a tensor autoequivalence of $\D$. Twisting on the right amounts to right multiplication by the corresponding regular-left bimodule. Thus the classes with this underlying left module form the left coset $bK$. The regular, spin and permutation left modules are pairwise inequivalent. Thus $|K|\le4$.

The nontrivial outer group automorphism of $A_4$ supplies an element of order two in $K$. It acts nontrivially on the linear characters, so it is not inner as a tensor autoequivalence. The autoequivalence transporting $\M$ to $\mathcal P$ gives a further element, since group automorphisms preserve the conjugacy class of the subgroup specifying a module category. Inner tensor autoequivalences of the symmetric category $\Rep(A_4)$ are isomorphic to the identity. Consequently $|K|\ge4$, and $|K|=4$. The three left module types already account for all twelve bimodule classes. Since the regular module has internal-end dimensions $1$ and $9$, the other eight classes are precisely the admissible ones.

Choose a presentation
\[
 B=\gen{r,s\mid r^6=s^2=1,\ srs=r^{-1}},\qquad
 K=\gen{r^3,s}.
\]
Every subgroup of order four in $D_{12}$ has this form after changing the reflection generator. The involutions outside $K$ are $r^ks$ with $k=1,2,4,5$. Conjugation by $K$ has the two orbits $\{rs,r^5s\}$ and $\{r^2s,r^4s\}$, as claimed.
\end{proof}

We now construct four models. Let $L_T=\mathrm{SL}_2(\mathbb F_3)$ and let $\sigma_T$ be conjugation by $\operatorname{diag}(1,-1)$, also denoting its pullback on representations. This is an involution inducing the nontrivial outer automorphism of $A_4=L_T/\{\pm I\}$. For $\epsilon,\delta\in\{0,1\}$, let $\mathcal T_{\epsilon,\delta}$ have degree-$i$ objects $(V,i)$ for which $-I$ acts on $V$ by $(-1)^i$, with $i\in C_2$. Take the usual intertwiners in each degree and set
\begin{equation}\label{tetra-product}
 (V,i)\otimes(W,j)=(V\otimes\sigma_T^{\epsilon i}W,i+j).
\end{equation}
Multiply the crossed-product associator by the normalized cocycle
\[
                    \eta_\delta(i,j,k)=(-1)^{\delta ijk}.
\]
The involution preserves parity, so these formulas define fusion categories of dimension $24$. The model $\mathcal T_{0,0}$ is $\Rep(L_T)$, and $\mathcal T_{1,0}$ is its parity-graded twist in the sense of \cite{BNY}.

\begin{theorem}\label{tetra24}
The categories satisfying \eqref{hyp} with $\C_{\ad}\simeq\Rep(A_4)$ and $\FPdim(\C)=24$ are precisely the four pairwise tensor-inequivalent categories $\mathcal T_{\epsilon,\delta}$.
\end{theorem}
\begin{proof}
First, each displayed model has the required simple generator. Let $V$ be the defining complex representation of the binary tetrahedral group $L_T\subset\mathrm{SU}(2)$. Its internal end in the degree-one left module is
\[
                         V\otimes V^*\simeq\one\oplus\rho.
\]
Thus the degree-one component is admissible, independently of $\epsilon$ and $\delta$. Theorem~\ref{eno} implies that $(V,1)$ tensor-generates $\mathcal T_{\epsilon,\delta}$ and that its adjoint subcategory is the degree-zero $\Rep(A_4)$.

For completeness, any category in the statement has universal grading group $C_2$, since the adjoint subcategory has dimension twelve. By Lemma~\ref{tetra-modules}, its generating bimodule, up to tensor autoequivalence of the base, has at most two possible classes. Indeed it must be an admissible involution, and changing the identification of the base acts by conjugation by $K$.

The central invertibles are
\[
 J=J(\Rep(A_4))\simeq\operatorname{Hom}(A_4,\bbC^\times)\simeq C_3,
\]
because $A_4$ has trivial center. For either action of $C_2$ on $J$, one has $H^q(C_2,J)=0$ for $q>0$ since positive-degree cohomology is annihilated by two, which is invertible on $J$. Hence the obstruction $O_3$ vanishes and the product system is unique up to equivalence. Also $H^4(C_2,\bbC^\times)=0$, while $H^3(C_2,\bbC^\times)=C_2$. The extension theory of Section~\ref{sec:extensions} therefore gives at most two extensions for each of the two bimodule orbits. Thus there are at most four unmarked classes.

It remains to distinguish the four constructed models. Their two-dimensional simples are $V,\chi V,\chi^2V$ in degree one. The defining representation $V$ is self-dual and $VV^*=\one\oplus\rho$, so its stabilizer under the linear characters is trivial. Thus precisely one of these three representations is self-dual before twisting. The automorphism $\sigma_T$ fixes $V$ up to isomorphism, since $V$ is the unique self-dual two-dimensional representation of $L_T$, and it interchanges $\chi$ and $\chi^2$. Formula~\eqref{tetra-product} consequently shows that the dual of a degree-one object $W$ has underlying representation $\sigma_T^{\epsilon}(W^*)$. There is exactly one self-dual two-dimensional simple when $\epsilon=0$, and there are three when $\epsilon=1$. This separates the two values of $\epsilon$ using fusion rules alone.

For fixed $\epsilon$, use second Frobenius--Schur indicators with the canonical positive spherical structure \cite{ENO,NS}. A self-dual simple has indicator $1$ or $-1$, and these indicators are preserved by tensor equivalences between pseudo-unitary categories. Twisting a $C_2$-graded category by $\eta_1$ changes the sign of the indicator of every self-dual odd simple. To see this explicitly, realize the twist as the diagonal subcategory of
\[
                  \C\boxtimes\Vect_{C_2}^{\eta_1},
             \qquad Y\in\C_i\longmapsto Y\boxtimes s^i,
\]
where $s$ is the nontrivial invertible. The normalized pointed-category calculation gives $\nu_2(s)=\eta_1(1,1,1)=-1$. Indicators multiply under Deligne products, directly from the pivotal rotation defining them, and the positive spherical structure restricts to the diagonal subcategory. Hence the sign changes as asserted. There are an odd number of self-dual two-dimensional simples, either one or three. Their indicator multiset cannot equal its negative because equality would require equal numbers of $1$ and $-1$. The two values of $\delta$ are therefore inequivalent. Together with the upper bound, this proves the theorem.
\end{proof}

\subsection{The exceptional solvable bases in every grading order}

In the following table $b$ is the degree-one bimodule and $J=J(\D)$. We distinguish the two tetrahedral reflection orbits by their action on $J$.

\begin{theorem}\label{solv-exceptional}
Under \eqref{hyp}, the unmarked tensor-equivalence classes with adjoint category $\Rep(A_4)$ or $\Rep(S_4)$ are given by the following table. Each row contributes one copy of $\mathcal Q(m)$ for each value of the product label in the last column.
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Base & $b$ & condition & action on $J$ & product labels\\
\midrule
$A_4$ & reflection & $2\mid m$ & $+1$ & $(C_3/mC_3)/\{\pm1\}$\\
$A_4$ & reflection & $2\mid m$ & $-1$ & one\\
$A_4$ & rotation of order $3$ & $3\mid m$ & $+1$ & $C_3/\{\pm1\}$\\
$A_4$ & rotation of order $6$ & $6\mid m$ & $-1$ & one\\
$S_4$ & transposition & $2\mid m$ & $+1$ & $C_2$\\
$S_4$ & $3$-cycle & $3\mid m$ & $+1$ & $C_2/mC_2$\\
\bottomrule
\end{tabular}
\end{center}
Here a group in the base column stands for its complex representation category. The scalar coordinate uses a choice of origin. In particular the tetrahedral and octahedral branches each have four classes at $m=2$. At $m=3$ they have six and three, respectively.
\end{theorem}

The number $S(m)$ is multiplicative and equals
\[
 S(m)=\sum_{d\mid m}|\mathsf U(d)/\mathsf U(d)^2|.
\]
Indeed units modulo $m$ map onto the units modulo every divisor $d$, and elements of additive order $d$ form a unit torsor modulo $d$. Thus $S(p^e)=1+2e$ for odd primes, $S(2)=2$, and $S(2^e)=4e-4$ for $e\ge2$. For example $S(6)=6$, so the table gives $36$ tetrahedral and $24$ octahedral classes at grading order six.

We first prove that a symmetric lift of the central lines rules out scalar translations by marked equivalences. In the order-three tetrahedral row the two signs on the product label will be realized for each fixed regrading. This will justify taking the two orbit sets in the table independently.

\begin{lemma}\label{central-lines}
Suppose a fixed $C_m$-extension $\mathcal A$ of $\D$ admits a lift of $J=J(\D)$ to central lines $L_j$ in $\mathcal Z(\mathcal A)$ which form a copy of $\Vect_J$ with its ordinary symmetric braiding. We fix the symmetric monoidal lift, including its coherent multiplication maps. The underlying objects lie in $\D$, and restriction of their half-braidings gives the prescribed central lines of $\D$ with their multiplication. For the fixed component homomorphism the marked extensions have coordinates
\[
                  (t,a)\in J/mJ\times H^3(C_m,\bbC^\times).
\]
An equivalence of the origin preserving the lift as a symmetric tensor functor, up to isomorphism and relabeling of $J$, acts by the ordinary pullbacks on these coordinates together with its action on $J$.
\end{lemma}
\begin{proof}
The half-braidings identify left and right multiplication by $L_p$ on each component. Hence the component action on $J$ is trivial. Write
\[
   c_{p,V}:L_p V\longrightarrow V L_p,\qquad
   \mu_{p,q}:L_p L_q\longrightarrow L_{p+q}
\]
for the half-braiding and the multiplication of the lift. Throughout this proof we suppress the original associators. Symmetry gives
$\mu_{q,p}c_{p,L_q}=\mu_{p,q}$.
Thus a product of lines has a canonical map to the line indexed by their sum, unchanged by reordering the factors with their braiding.

For a normalized $\lambda\in Z^2(C_m,J)$ put
\[
                       V_i\otimes_\lambda W_j=L_{\lambda(i,j)}V_iW_j .
\]
For a triple in degrees $i,j,k$, collect the two inserted lines at the left on each side. On the right-associated side this uses $c_{\lambda(j,k),V_i}^{-1}$. Both collections give the line indexed by
\[
          \lambda(i,j)+\lambda(i+j,k)=\lambda(j,k)+\lambda(i,j+k).
\]
Use the resulting comparison as associator and multiply it by a normalized scalar $3$-cocycle $\eta$. In the pentagon the two ways of moving a line past successive ordinary factors agree by the half-braiding axiom. Interchanging two collected lines makes no change by symmetry. The remaining equation is $\delta\eta=1$. This is the symmetric case of associative zesting \cite[Sec.~3]{Zest}. The $L_p$ stay central with their given multiplication, since moving them past a product crosses the inserted line with trivial double braiding. The two torsor statements in Section~\ref{sec:extensions} now give all products and all scalar twists.

We determine the marked equivalences from $(\lambda,\eta)$ to $(\lambda',\eta')$. Identify the neutral restriction with the identity. By the bimodule description in Section~\ref{sec:extensions}, the component functors are, up to bimodule isomorphism,
\[
                     F_i(V_i)=L_{p_i}V_i,\qquad p_0=0 .
\]
In the direction $F_i(V_i)\otimes_{\lambda'}F_j(W_j)\to
 F_{i+j}(V_i\otimes_\lambda W_j)$, the two product functors differ by the central line of class
$\lambda'(i,j)+p_i+p_j-p_{i+j}-\lambda(i,j)$. They are isomorphic precisely when
\[
 \lambda'(i,j)-\lambda(i,j)=p_{i+j}-p_i-p_j=-(\delta p)(i,j).
\]
When this holds, the tensorator on $V=V_i$ and $W=W_j$ is the composite
\[
\begin{aligned}
 L_{\lambda'(i,j)}L_{p_i}V L_{p_j}W
   &\longrightarrow L_{\lambda'(i,j)}L_{p_i}L_{p_j}VW\\
   &\longrightarrow L_{p_{i+j}}L_{\lambda(i,j)}VW .
\end{aligned}
\]
The first arrow uses $c_{p_j,V}^{-1}$. The second multiplies the three lines by $\mu$ and splits their sum by $\mu^{-1}$. For $i=0$ or $j=0$ these are the specified module constraints.

For a third object $U_k$, move all lines to the left of $VWU_k$ in the two tensor functor composites. For the composite that first combines $V$ and $W$, the collected line has index
\[
 p_i+p_j+p_k+\lambda'(i,j)+\lambda'(i+j,k)
     =p_{i+j+k}+\lambda(i,j)+\lambda(i+j,k).
\]
The composite that first combines $W$ and $U_k$ gives the same expression with the two cocycle terms grouped as $(j,k),(i,j+k)$ on each side. The half-braiding of a product of lines is the composite of their half-braidings, and each $\mu$ is a morphism in the center. Thus collecting before or after multiplying the lines gives identical crossings past $V$ and $W$. Symmetry makes the two orderings agree under $\mu$. For equal scalar cocycles the two composites agree.

Any other comparison on a pair differs by a scalar $\beta(i,j)$ by Lemma~\ref{component-defect}. The tensor functor equation becomes
\[
 \frac{\eta(i,j,k)}{\eta'(i,j,k)}
  =\frac{\beta(j,k)\beta(i,j+k)}{\beta(i+j,k)\beta(i,j)}
  =(\delta\beta)(i,j,k).
\]
In particular a $1$-cocycle $p$ preserves the product and acts trivially on the scalar class. We obtain precisely $H^2(C_m,J)\times H^3(C_m,\bbC^\times)$ as claimed. All constructions use the prescribed symmetric lift, so an equivalence preserving it transports both cocycles by the indicated pullbacks and relabeling.

Finally, the carry cocycle $\lambda(i,j)=\lfloor(i+j)/m\rfloor\,t$ represents $t\bmod mJ$ on $0\le i,j<m$. Pullback along $i\mapsto ui$ sends $t$ to $ut$, by taking the $m$th power of a lift of the cyclic generator in the central extension. On the scalar coordinate it acts by $u^2$ as in Section~\ref{sec:extensions}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{solv-exceptional}]
\emph{Components and their actions.}
For $\Rep(A_4)$ use Lemma~\ref{tetra-modules}, with $K=\langle r^3,s\rangle$ the subgroup induced by base autoequivalences. Let $b_0$ be the spin component of $\Rep(L_T)$ and let $z$ denote the base automorphism $\sigma_T$. The spin component is an involution outside $K$ and acts trivially on $J=C_3$, since every character lifts centrally to the symmetric category $\Rep(L_T)$. The automorphism $z$ preserves the spin bimodule by its lift to $L_T$, and inverts $J$. The centralizer in $K$ of any reflection outside $K$ is $\{1,r^3\}$, so $z=r^3$. Hence $zb_0$ is the other admissible reflection orbit and acts by inversion. Indeed multiplication by $r^3$ changes the parity of the reflection exponent, whereas conjugation by $K$ preserves it. The remaining admissible elements are $r^{\pm2}$ and $r^{\pm1}$, of orders three and six. Since $r^3$ acts by inversion on $J$, $r$ does also.

For $\Rep(S_4)$ the internal-end dimension formula used in Lemma~\ref{tetra-modules} allows either a two-dimensional projective representation of $S_4$, or a line on a subgroup of index four. The ordinary two-dimensional representation factors through $S_3$ and its internal end cannot generate. The nontrivial multiplier gives the binary octahedral spin module whose defining representation has faithful rotation summand in its end. Every index-four subgroup is a point stabilizer $S_3$ (a subgroup of order six normalizes its subgroup of order three), with trivial multiplier. The permutation algebra on four letters generates $\Rep(S_4)$. The spin and permutation modules are inequivalent as left modules by the subgroup classification. The spin graph is the binary octahedral graph $\tE_7$. For the permutation module let $U$ be the two-dimensional simple of $S_3$. In the order trivial, sign, two-dimensional, standard and sign-twisted standard, the five restrictions are
\[
       \one,\quad \operatorname{sgn},\quad U,\quad
       \one\oplus U,\quad \operatorname{sgn}\oplus U .
\]
The resulting rooted graph is again $\tE_7$. Uniqueness of the rooted index-four standard invariant as in Theorem~\ref{struct} transports the two algebras into one another by a base autoequivalence. In particular both modules admit invertible right actions. Since $\BrPic(\D)=S_3$ \cite[Sec.~8.2]{NR}, the coset argument of Lemma~\ref{tetra-modules} gives $|K|\le2$. The base autoequivalence interchanging the two nonregular left modules gives $|K|=2$. All four elements outside $K$ are admissible. The two transpositions outside $K$ form one orbit under $K$, as do the two $3$-cycles. Here $J=C_2$ has trivial action.

\emph{Reflection and transposition rows.}
For $b_0$ and for an octahedral transposition, pull the binary polyhedral parity category back along $C_m\to C_2$. Pullback of a grading here means taking a separate copy of its component of degree $i\bmod d$ in each degree $i\in C_m$, with the inherited product and associator. The ordinary character lines lift symmetrically, so Lemma~\ref{central-lines} applies. Regradings lift by relabeling the copies. In the tetrahedral case the stabilizer $\{1,z\}$ lifts by the group automorphism of the binary tetrahedral group and induces either sign on the product coordinate. In the octahedral case the stabilizer in $K$ is trivial and every unit modulo even $m$ is odd. These observations give the first and fifth rows.

For $zb_0$ use the pullback of $\mathcal T_{1,0}$. Its action on $J=C_3$ is inversion. The cyclic norm is zero and the generator minus the identity acts by $-2$, an automorphism of $J$. Thus all positive-degree group cohomology with coefficients in $J$ vanishes. In particular there is only one product system. A possible change of the scalar class by component equivalences would have to come from a $J$-valued $1$-cocycle. Every such cocycle is principal and is implemented by conjugation by its defining central line of $\D$, with the half-braiding identifying its restriction to $\D$ with the identity. Removing that tensor autoequivalence leaves only scalar $2$-cochains. Hence the marked scalar classes are distinct. The stabilizer and all regradings lift on the explicit model just as for $b_0$, giving the second row.

\emph{Order three.}
Fix one of the two inverse degree-one classes $b$ of order three. Consider first $m=3$. In the octahedral case the obstruction groups $H^3(C_3,C_2)$ and $H^4(C_3,\bbC^\times)$ vanish, so an extension exists. The product system is unique up to equivalence because $H^2(C_3,C_2)=0$. Its sign line has a unique central lift of order two. Indeed $\mathcal Z(\mathcal A)$ is the equivariantization of the relative center \cite[Theorem~3.5]{GNN}. The sign is fixed, and its obstruction to an equivariant structure lies in $H^2(C_3,\bbC^\times)=0$. Let $E_{\mathrm{sgn}}$ consist of central lines with underlying object in the neutral component whose restricted central line is $\one$ or the sign. Restriction gives an exact sequence of abelian groups
\[
 1\longrightarrow\widehat C_3\longrightarrow E_{\mathrm{sgn}}
       \longrightarrow\langle\mathrm{sgn}\rangle\longrightarrow1 .
\]
The kernel consists of the equivariant structures on the unit, and a chosen lift of the sign gives surjectivity. The $2$-primary subgroup maps isomorphically to $\langle\mathrm{sgn}\rangle$. Its nontrivial element is the unique order-two lift of the sign, with self-braiding inherited from the neutral component.

For the tetrahedral case start with the modular category $\mathrm{SU}(3)_3$ \cite[Sec.~6.3.1]{Zest}. Its degree-zero simples have dimensions $1,1,1,3$, and the other two components each have three simples of dimension two, permuted freely by the character $g$ of order three. For the fundamental object $x$, this gives $xx^*=\one\oplus Y$ with $\FPdim(Y)=3$. Each $g^i$ fixes $Y$ and hence occurs in $YY^*$, so $Y$ generates the neutral component. The generation argument of Theorem~\ref{eno} gives $\mathcal A=\gen{x}$. Now Theorems~\ref{graph}--\ref{struct} identify the base with $\Rep(A_4)$. Its bimodule class $b$ satisfies $b^3=1$ by the $C_3$-grading. The degree-one component has three simples and the regular module has four, so $b\ne1$ and its order is exactly three. The three character lines have twist one and form a Tannakian subcategory, and the braiding of $\mathcal A$ gives a symmetric central lift of $J$. Conjugating the chosen base identification allows either inverse orientation of $b$.

In either case we choose a period-three origin and a central lift preserved by the required changes of markings. Let
\[
 P=\{(k,v)\in K\times(\mathbb Z/3)^\times:
                    kbk^{-1}=b^v\}.
\]
Projection identifies $P$ with $K$, a $2$-group. It acts on marked extensions and transports their symmetric central lifts, including the induced action on $J$. For the octahedral base there are three scalar choices and a unique sign lift on each. A $2$-group acting on this odd set fixes a pair.

For the tetrahedral base, first apply Lemma~\ref{central-lines} to the modular origin. It gives nine marked classes, denoted $(p,s)$ in the coordinates of \cite[Sec.~6.3.1]{Zest}, and supplies a symmetric lift on each. The class $p=1$ is the unique product with its based ring, while $p=0,2$ have the ordinary $\mathrm{SU}(3)_3$ ring. Indeed the direct cube computation \eqref{tetra-cube} below, which uses only the zesting product, shows that precisely for $p=1$ the cube of a two-dimensional simple omits $\one$. Hence $P$ preserves $p=1$. On its scalar torsor every element of $P$ acts by a translation because transporting a scalar twist pulls its class back by $v$, and $v^2=1$ modulo three. These translations give a homomorphism $P\to C_3$, necessarily trivial. We may therefore take the specific marked origin $(1,2)$.

There are three isomorphism classes of symmetric lifts on this origin. A lift of the chosen generator of $J$ differs from the inherited one by a grading character. Their tensor cubes are trivial, their self-braidings agree, and the cyclic system of lines has a unique tensor structure up to isomorphism since $H^2(C_3,\bbC^\times)=0$. Self-equivalences fixing the markings preserve each lift because their component functors multiply by $L_{p_i}$, which commute symmetrically with $J$, and normalized scalar constraints are one if a degree is zero. Thus $P$ acts on the three lifts and fixes one of them. With this choice every element of $P$ is realized by an equivalence transporting the chosen central lines. The octahedral fixed pair above has the same property.

For $3\mid m$ pull back the chosen origin and its symmetric lift to $C_m$. For each unit $u$ modulo $m$, put $v=u\bmod3$ and take $k$ with $(k,v)\in P$. Apply its equivalence to the objects and send the labels $i$ to $ui$. This lifts the change of markings. Lemma~\ref{central-lines} gives the product and scalar coordinates over $C_m$.

In the tetrahedral case the kernel of $P\to(\mathbb Z/3)^\times$ consists of the identity and $(z,1)$. Thus for this same $u$ the two choices $k$ and $zk$ act with opposite signs on $J=C_3$. Since $u$ is a unit modulo three, the possible images of $t$ are $t$ and $-t$, both with the same scalar action $a\mapsto u^2a$ in the pullback convention. This gives independent orbits on the two coordinates. In the octahedral case $J=C_2$ and $J/mJ$ vanishes for odd $m$. For even $m$ each $u$ is odd and fixes both product labels. Universality of the grading exhausts the possible changes of markings in both cases.

\emph{Order six in the tetrahedral case.}
The preceding argument required a separate equivalence for each compatible change of markings. For the crossed product at period six we need these equivalences to form a coherent action on the chosen period-three origin $\mathcal A$. The group of tensor autoequivalence classes of the chosen origin inducing markings in $P$ surjects onto $P$. Its kernel is a $3$-group. Indeed, with markings fixed the component assignment takes values in $Z^1(C_3,J)=\operatorname{Hom}(C_3,C_3)$, since the order-three component acts trivially on $J=C_3$. Its kernel is a quotient of $H^2(C_3,\bbC^\times)=0$ by the product-constraint argument of Lemma~\ref{central-lines}. There is no ambiguity from an automorphism of the restricted identity functor, since $U_{\Rep(A_4)}=1$. A Sylow $2$-subgroup therefore maps isomorphically to $P$. This homomorphism to tensor autoequivalence classes lifts to a coherent action. The obstruction belongs to $H^3(P,\Aut_\otimes(\mathrm{Id}_{\mathcal A}))$ by \cite[Props.~7.4,~7.8]{H}. The coefficient group is $\widehat{U_{\mathcal A}}=\widehat C_3$, so the obstruction vanishes by coprimality.

Write $F_k$ for this action, labeling $P$ by $k\in K$. For $6\mid m$ take $(V,i)$ with $V\in\mathcal A_{i\bmod 3}$ and product
\[
             (V,i)(W,j)=(V\otimes F_z^{\,i\bmod2}(W),\,i+j).
\]
Here $F_z^0=\mathrm{Id}$ and $F_z^1=F_z$. The element $z$ preserves the $C_3$-degrees. Write $c_{g,h}:F_gF_h\to F_{gh}$ for the multiplication maps of the normalized action. The restriction to $\gen z$ gives the crossed-product associator, including $c_{z,z}:F_z^2\to\mathrm{Id}$. The generating bimodule has class $bz$ of order six. It acts on $J$ by inversion, so the argument for $zb_0$ gives a unique product and distinct marked scalar twists.

For a unit $u$ modulo $m$ take $(k,u\bmod3)\in P$. Since $u$ is odd, the functor $(V,i)\mapsto(F_k V,ui)$ has the required parity. For $h=1,z$ use
\[
        \theta_{k,h}=c_{h,k}^{-1}c_{k,h}:F_kF_h\longrightarrow F_hF_k .
\]
These maps exist since $K$ is abelian. For $h,h'\in\gen z$ they satisfy
\[
 (c_{h,h'}F_k)(F_h\theta_{k,h'})(\theta_{k,h}F_{h'})
    =\theta_{k,hh'}(F_kc_{h,h'}).
\]
Indeed, after composition with $c_{hh',k}$ both sides are the multiplication from $F_kF_hF_{h'}$ to $F_{khh'}$ by the action pentagon. For $h=h'=z$ this proves compatibility with $F_z^2\simeq\mathrm{Id}$. For objects of degrees $i,j$ the tensorator first uses $\theta_{k,z^{i\bmod2}}^{-1}$ on the second factor and then the tensorator of $F_k$. The displayed identity and monoidality of the $c_{g,h}$ give its coherence.

Indeed $k(bz)k^{-1}=(bz)^u$ is equivalent to $kbk^{-1}=b^u$ since $z$ is central and $u$ is odd. This accounts for all compatible pairs. Thus the scalar action is the square action. In all six rows the chosen origins prove $O_3=0$, and $O_4=0$ for every cyclic grading.
\end{proof}

\subsection{The two fusion rings in dimension thirty-six}\label{sec:dim36}

Let $\mathcal A_{p,s}$ be the underlying fusion category of the associative zesting of $\mathrm{SU}(3)_3$ labeled by $(p,s)\in C_3^2$ in \cite[Prop.~6.3 and Sec.~6.3.1]{Zest}. Our pair $(p,s)$ corresponds to $(a,b)$ in that reference. We reserve $w$ for the root called $s$ in the braided zesting there. The label $p$ specifies the invertible object inserted when addition of degrees produces a carry. Increasing $s$ by one multiplies the associator by the scalar cocycle
\[
        \omega(i,j,k)=\xi^{\,k\lfloor(i+j)/3\rfloor},\qquad 0\le i,j,k<3 ,
\]
where $\xi$ is $\exp(-2\pi\mathrm{i}/3)$, the primitive cube root in the grading character \cite[(6.16)--(6.17)]{Zest}. We write $\varepsilon=\nu_3(\delta_1)$ for the third Frobenius--Schur indicator of the degree-one line in $\Vect_{C_3}^{\omega}$. This primitive cube root fixes the indicator convention in the following statement.

Write $x$ for the fundamental object of degree one, $\rho$ for the three-dimensional neutral simple and $g$ for the invertible object of highest weight $3\varpi_1$. The ordinary tensor cube is $\one\oplus g\oplus2\rho$, since every summand of the classical cube lies in the level-three alcove. In taking this cube exactly one carry occurs. As $g\rho\simeq\rho$, the product with label $p$ gives
\begin{equation}\label{tetra-cube}
                  x^{\otimes3}\simeq g^p\oplus g^{p+1}\oplus2\rho .
\end{equation}
For clarity, the two ordinary products can be identified directly. Write $z$ for the ordinary dual of $x$ and $z_p=g^{-p}z$ for its dual in product $p$. In that product
\[
     xz_p=\one\oplus\rho,\qquad
     x^2=g^p z_p\oplus g^{p+1} z_p,\qquad
     \rho x=\bigoplus_{j=0}^2g^j x .
\]
Indeed $xz$ incurs one carry, while $x^2$ and $\rho x$ incur none. These rules, their duals, the neutral multiplication and the $g$-action determine all products, since the based ring is commutative and the two nonzero degrees are the orbits of $x$ and $z_p$. Sending $g$ to $g^{-1}$, $x$ to $x$ and $z_0$ to $z_2$ identifies the products $p=0$ and $p=2$. In this ordinary ring every two-dimensional simple is $g^a x$ or its dual, and its cube contains $\one$ exactly once. Equation~\eqref{tetra-cube} distinguishes the ring with $p=1$, since there the cube of $x$ has zero multiplicity at $\one$.

\begin{corollary}[The tetrahedral case in dimension $36$]\label{cor:tetra36}
Each of these two based rings has exactly three categorifications over $\bbC$ up to tensor equivalence. The table gives a single class for each row and each $s\in C_3$. The indicated value holds for every two-dimensional simple $Y$ in that class.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Based ring & Zesting representatives & Indicator of $Y$\\
\midrule
Ordinary $\mathrm{SU}(3)_3$ & $\mathcal A_{0,s},\ \mathcal A_{2,s+1}$ & $\nu_3(Y)=\varepsilon^s$\\
Second ring & $\mathcal A_{1,s}$ & $\nu_6(Y)=2\varepsilon^{\,2(s-2)}$\\
\bottomrule
\end{tabular}
\end{center}
All six categories are solvable and nongroup-theoretical.
\end{corollary}
\begin{proof}
Tensor generation by $x$, the rooted graph, and the based subring generated by $xx^*$ depend only on the fusion coefficients. In these rings $xx^*=\one\oplus\rho$ and $\rho^2=\one\oplus g\oplus g^2\oplus2\rho$. Hence $\gen{xx^*}$ contains all four neutral simples $\one,g,g^2,\rho$. For every simple $Y$, the object $YY^*$ has degree zero. Thus $\gen{xx^*}=\C_{\ad}$ has dimension twelve. Theorems~\ref{graph} and~\ref{struct} identify it with $\Rep(A_4)$, and the universal grading has order three. Lemma~\ref{central-lines} at the ordinary modular origin exhausts the marked possibilities by the nine pairs $(p,s)$. The base change $z$ of Theorem~\ref{solv-exceptional} acts on the three product classes by an affine map with linear part $-1$. It fixes $p=1$ by \eqref{tetra-cube} and exchanges $0$ and $2$. Hence every $\mathcal A_{0,s}$ is equivalent, after forgetting the markings, to some $\mathcal A_{2,s'}$.

We determine $s'$ using indicators for the canonical positive spherical structure, which tensor equivalences preserve \cite{ENO,NS}. We specify the conventions for the three modular choices to avoid any ambiguity in the product and scalar labels. With our $(p,s)$ the braiding condition is $p+s=0$ in $C_3$. By \cite[Props.~6.4--6.5 and Sec.~6.3.1]{Zest}, for $(0,0),(2,1),(1,2)$ the twists in degree $i$ are obtained by multiplying the original twists by $w^{-i^2}$, where $w^3=\xi^{-s}$. Put $\zeta_9=\exp(2\pi\mathrm{i}/9)$. The original nonzero degrees each have twist exponents $\{2,5,8\}$ relative to $\zeta_9$. Choosing $w=1,\zeta_9,\zeta_9^{-1}$, respectively, gives in each nonzero degree
\[
 \begin{array}{c|ccc}
 (p,s)&(0,0)&(2,1)&(1,2)\\ \hline
 \text{exponents modulo }9&\{2,5,8\}&\{1,4,7\}&\{0,3,6\}.
 \end{array}
\]
In each case the neutral twists are $1,1,1,-1$. These ribbon structures are modular by the same reference. Their spherical structures agree with the positive one, since the ratio of two spherical structures is a sign character of $U_{\C}=C_3$. In either ordinary modular category the pivotal rotation on $\Hom(\one,Y^{\otimes3})$ acts on a one-dimensional space and its cube is the identity. Its trace $\nu_3(Y)$ is real by \cite[Theorem~7.5 and Remark~7.6]{NSexp}. The only real cube root of unity is $1$.

For $\C=\mathcal A_{1,2}$ the modular twist matrix, normalized by $\theta_{\one}=1$, satisfies $T^6=I$ by the preceding computation. Put $d_A=\FPdim(A)$. All twist ratios have sixth power one, so the modular indicator formula \cite[Theorem~7.5]{NSexp} reduces to
\[
                 \nu_6(Y)=\frac{1}{36}\sum_{A,B\in\Simples(\C)}
                                  N_{AB}^Y d_A d_B=d_Y=2 .
\]
Here $\sum_BN_{AB}^Y d_B=d_A d_Y$ by rigidity and $\sum_A d_A^2=36$.

Finally, a twist by $\omega^k$ is realized in the diagonal subcategory of the Deligne product with $\Vect_{C_3}^{\omega^k}$, as in Theorem~\ref{tetra24}. Indicators multiply there. For $Y$ in degree $j=1,2$ and $h\ge1$, the pointed factor multiplies $\nu_{3h}(Y)$ by $\varepsilon^{khj^2}=\varepsilon^{kh}$. Indeed the cyclic cocycle evaluation on $(j,[tj]_3,j)$ for $0\le t<3h$ has $hj$ carries, each with exponent $kj$, where $[u]_3$ denotes the least nonnegative residue of $u$. The pointed indicator formula \cite[Theorem~4.2, with trivial subgroup]{SI} therefore gives the stated power of the defining value $\varepsilon$. Starting at scalars $0,1,2$ for products $0,2,1$, respectively, gives the two rows of the table. On the ordinary ring the equivalence already supplied by $z$ requires $\varepsilon^s=\varepsilon^{s'-1}$, hence $s'=s+1$. In each row the three values are distinct. This proves the unmarked count.

Solvability follows from Corollary~\ref{solvable}. For the ordinary ring, \cite[Theorem~4.17(a),(c)]{BGH} gives nongroup-theoreticity. For the second ring apply part~(b) to its braided representative $\mathcal A_{1,2}$. All three representatives are scalar twists of this category, so part~(c) applies to all three.
\end{proof}

\smallskip\noindent\emph{The quantum parameter in the ordinary ring.}
The reconstruction theorem of Kazhdan and Wenzl \cite{KW} supplies the quantum-group models and scalar twists for the ordinary ring. For comparison, the existence statement is recalled in \cite[Theorem~5.1]{FMR}. The uniqueness up to inversion stated there requires care when $q$ denotes a primitive twelfth root. For $\zeta=\exp(2\pi\mathrm i/12)$ the inversion orbits are $\{\zeta,\zeta^{11}\}$ and $\{\zeta^5,\zeta^7\}$. Changing $q$ to $-q$ exchanges them and preserves the underlying tensor category in this case.

Indeed, in the notation of \cite[Lemma~4.22]{LW}, when $\operatorname{ord}(q^2)=k+N$ the Hecke parameter $Q$ and the corresponding determinant scalar $\tau$ can be chosen as
\[
                   Q=q^{-2},\qquad \tau=(-1)^Nq^{1-N}.
\]
At $N=k=3$ we may take the same pair $(q^{-2},-q^{-2})$ for both $q$ and $-q$. By \cite[Proposition~4.19]{LW} there is a tensor equivalence matching the simple labels, so it preserves their $C_3$-degrees and intertwines equal scalar twists. This accounts for the sign ambiguity in the quantum parameter. The count in Corollary~\ref{cor:tetra36} follows independently from equivalences and indicators. In all six classes the generator and its dual have distinct degrees in $C_3$.

\section{The dihedral branches}\label{sec:dihedral}
\subsection{A double-coset criterion for adjoint generation}
For a subgroup $H$ of order two, a simple of dimension two is supported on a double coset outside the normalizer of $H$. Gelaki's criterion \cite[Theorem~6.6(1)]{GelakiGen} detects tensor generation there. We determine the additional condition imposed by \eqref{hyp} by computing the support of the subcategory generated by the adjoint product.

For any subgroup $B\le G$, let $R(B,\mu)$ be the subgroup algebra in $\Vect_G^\omega$ defined by a trivialization $\mu$ of $\omega|_B$. By the convention in Section~\ref{sec:fil} the multiplication scalars satisfy $d\mu=(\omega|_B)^{-1}$ for the usual inhomogeneous coboundary. Write $\Fcat_{\omega,\mu}(G,B)=\Bimod_{\Vect_G^\omega}(R(B,\mu))$ with tensor product over $R(B,\mu)$. We abbreviate this to $\Fcat_\omega(G,B)$ when the trivialization is unique up to coboundary, and write $\Fcat_1(G,B)$ when both cochains are trivial.

Fix a representative $g$ of a double coset $BgB$ and put $B_g=B\cap gBg^{-1}$. A simple bimodule $Y_{g,\pi}$ on this coset is determined by an irreducible projective representation $\pi$ of $B_g$ with the prescribed multiplier \cite[Example~9.7.4]{EGNO}. The fiber at $g$ affords $\pi$, and left and right multiplication identify all the fibers on the coset as vector spaces. Since $|BgB|=|B|[B:B_g]$, dividing the underlying dimension by $\FPdim R(B,\mu)=|B|$ as in \cite[Exercise~7.16.9(i)]{EGNO} gives
\begin{equation}\label{double-coset-dimension}
       \FPdim(Y_{g,\pi})=[B:B_g]\dim_{\bbC}(\pi).
\end{equation}

Let $G$ be a finite group and let $H\le G$ have order two. Fix $[\omega]\in H^3(G,\bbC^\times)$ with $[\omega]|_H=0$, and let $R$ be the subgroup algebra. For $H\le K\le G$ we use $\Fcat_\omega(K,H)$ with the restricted cocycle $\omega|_K$. Its dimension is $|K|$ by Morita equivalence. Write $F_g=R\otimes\delta_g\otimes R$ for the free bimodule on the line of degree $g$. Its Frobenius--Perron dimension in the bimodule category is $|H|=2$.

\begin{lemma}\label{groups}
Let $\C=\Fcat_\omega(G,H)$, where $|H|=2$, and let $N$ be the normal closure of $H$ in $G$. The simple two-dimensional tensor generators satisfying \eqref{hyp} are precisely the $F_a$, indexed by the double cosets $HaH$ for which
\[
      a\notin N_G(H),\qquad \gen{H,a}=G,\qquad
      \gen{H,aHa^{-1}}=N .
\]
For such a generator, $\C_{\ad}=\Fcat_{\omega|_N}(N,H)$ and $U_{\C}\simeq G/N$.
\end{lemma}

\begin{proof}
If $g$ normalizes $H$, every simple over $HgH$ has dimension one by \eqref{double-coset-dimension}, since $H\simeq C_2$ and $H^2(C_2,\bbC^\times)=0$. If $g\notin N_G(H)$, the intersection is trivial. There is then one simple isomorphism class supported on $HgH$, of Frobenius--Perron dimension two. The free bimodule $F_g$ has this support and this dimension, so it is itself that simple object. For $a\notin N_G(H)$, the subgroup $H$ is nonnormal of order two, hence $\operatorname{core}_G(H)=1$. Gelaki's core-free criterion \cite[Theorem~6.6(1)]{GelakiGen} now gives $\gen{F_a}=\C$ exactly when $\gen{H,a}=G$.

It remains to identify the subgroup detected by the adjoint product. We use the free-bimodule identity
\begin{equation}\label{mult}
 F_p\otimes_R F_q \simeq \bigoplus_{h\in H} F_{phq}.
\end{equation}
Indeed the middle free factors leave one copy of $R$, whose underlying object is $\bigoplus_{h\in H}\delta_h$. Associator scalars do not change this direct-sum identity. Also $F_{hph'}\simeq F_p$ for $h,h'\in H$, by the regular module actions, and $F_a^*\simeq F_{a^{-1}}$ by uniqueness in the inverse double coset. Every simple $Y$ over $HgH$ occurs in $F_g$, since free-bimodule adjunction gives $\Hom_{R\text{-}R}(F_g,Y)\simeq\Hom(\delta_g,Y)\ne0$.

For $a\notin N_G(H)$ put $K=\gen{H,aHa^{-1}}$. We claim that
\[
             \gen{F_aF_a^*}=\Fcat_{\omega|_K}(K,H).
\]
Indeed, \eqref{mult} gives $F_aF_a^*\simeq\bigoplus_{h\in H} F_{aha^{-1}}$. In particular $F_1$ occurs, and $F_h\simeq F_1$ for every $h\in H$. Since $F_p\otimes_R F_q$ contains $F_{pq}$, products of these summands give every $F_k$ for $k\in K$. By the adjunction above, every simple supported in $K$ belongs to $\gen{F_aF_a^*}$. The reverse inclusion follows because tensor products over $R$ and duals preserve support in $K$.

If $F_a$ satisfies \eqref{hyp}, then for any $g\notin N_G(H)$ the object $F_g$ is simple, so $F_gF_g^*\in\gen{F_aF_a^*}$. The same formula shows that $gHg^{-1}\subseteq K$. This is automatic for $g\in N_G(H)$, so $K=N$. Conversely, grading the bimodules by cosets of $N$ gives a faithful $G/N$-grading with neutral component $\Fcat_{\omega|_N}(N,H)$. When $K=N$, we have
\[
  \gen{F_aF_a^*}\subseteq\C_{\ad}\subseteq
  \Fcat_{\omega|_N}(N,H)=\gen{F_aF_a^*}.
\]
The grading is then universal by \cite[Corollary~4.14.8]{EGNO}.
\end{proof}

\subsection{Dihedral even parts and pointed extensions}
Put $N=D_{2r}=\langle x,s\mid x^r=s^2=1,\ sxs=x^{-1}\rangle$, $H=\langle s\rangle$ and $t=xs$. We identify $H^3(N,\bbC^\times)$ with $H^4(N,\mathbb Z)$ by the exponential sequence.

\begin{proposition}\label{dihedral-classes}
Restriction to $\langle x\rangle$ identifies the classes trivial on both reflection subgroups with $\mathbb Z/r$. Every one of these $r$ classes occurs in Theorem~\ref{struct}.
\end{proposition}
\begin{proof}
For the split extension $C_r\to N\to C_2$, the only possibly nonzero terms of total degree four on the integral Lyndon--Hochschild--Serre $E_2$ page have bidegrees $(0,4),(2,2),(4,0)$. Their orders are $r,\gcd(2,r),2$. Indeed inversion acts by $-1$ in degree two and by $+1$ in degree four on $H^*(C_r,\mathbb Z)$. Let $V$ be the complexification of the usual real plane representation of $N$. Its second Chern class restricts to a generator on $C_r$ (its weights are $1,-1$), and vanishes on each reflection (its eigenlines are trivial and sign). The square of the first Chern class of the reflection-sign character restricts nontrivially on both reflections. For even $r$ there is also a linear character taking opposite signs on $s$ and $t$. Its squared first Chern class separates the two restrictions. We can cancel its rotation restriction using $c_2(V)$. These classes attain the upper bound from the spectral sequence. For odd $r$ the two reflections are conjugate. This proves the restriction assertion in all cases, including $r=2$.

For realization embed $N=\langle y^2,s\rangle$ in $D_{4r}=\langle y,s\rangle$ with $y$ of order $2r$. The plane representation extends to $D_{4r}$. Choose a multiple of its second Chern class giving the prescribed class on $N$ and let $\Omega$ be a corresponding scalar cocycle. In $\Fcat_\Omega(D_{4r},H)$ use the double coset of the involution $ys$. Its conjugate of $s$ is $y^2s$, and $s$ and $ys$ generate $D_{4r}$. The normal closure of $H$ is $N=\gen{s,y^2s}$. Thus Lemma~\ref{groups} gives a simple tensor generator of dimension two satisfying \eqref{hyp}, with $\C_{\ad}=\Fcat_{\Omega|_N}(N,H)$.
\end{proof}

\begin{theorem}\label{dihedral-large}
Let $r=3$ or $r\ge5$. The dihedral categories of type $\tD_{r+2}$ satisfying \eqref{hyp} are classified, up to unmarked tensor equivalence, by triples $(E,H,[\Omega])$ satisfying the following conditions.
\begin{enumerate}
\item $E$ contains $N=D_{2r}$ as a normal subgroup, $H=\langle s\rangle$ is a reflection subgroup, and $E/N=C_m$.
\item Some lift $a$ of a generator of $C_m$ satisfies $\langle s,asa^{-1}\rangle=N$.
\item $[\Omega]\in H^3(E,\bbC^\times)$ restricts trivially to $H$.
\end{enumerate}
Two triples are equivalent exactly when a group isomorphism takes the distinguished subgroup to a conjugate and transports the cohomology class. The corresponding category is $\Fcat_\Omega(E,H)$. In particular all these categories are group-theoretical.
\end{theorem}
\begin{proof}
Fix the neutral model $\D=\Fcat_\omega(N,H)$. Transport its graded extension across the Morita equivalence with $\mathcal P=\Vect_N^\omega$. Concretely take bimodules in $\C$ over the algebra $R=\one\oplus g$ of the proof of Theorem~\ref{struct}. In the displayed model $g$ is the sign representation over the identity double coset. This gives an extension $\mathcal A$ with neutral category $\mathcal P$, and taking bimodules over the subgroup algebra of $H$ recovers $\C$ by double duality. Faithfulness after passing to bimodules follows by taking free bimodules in every degree. Indeed $R\otimes Y\otimes R$ is nonzero and has the same degree as $Y$.

We show that $\mathcal A$ is pointed. Let $\mathcal W$ be its degree-one $\mathcal P$-bimodule category. Its right $H$-module objects form an indecomposable left $\mathcal P$-module category, since $\mathcal W$ is invertible. Such a module is the category of right modules over a twisted subgroup algebra on some $L\le N$, with the appropriate trivialization of $\omega|_L$. Thus the degree-one left $\D$-module of $\C$ is the category of $H$--$L$ bimodules in $\mathcal P$ (with these algebra structures). A simple object over $HqL$ is described by a projective irreducible $\pi$ of $H\cap qLq^{-1}$. Put $h=|H\cap qLq^{-1}|\in\{1,2\}$. In either case $\dim\pi=1$. The dimension of its internal end in $\D$ is
\[
                       \frac{|H|\,|L|}{h^2}.
\]
Indeed its underlying graded dimension is $|H||L|/h$. Tensoring over $L$ with the dual divides the square of this dimension by $|L|$, and the passage to $H$-bimodule dimension divides by $|H|$. The first division also follows by decomposing into right and left free $L$-orbits. Its internal end has support contained in $HqLq^{-1}H$. To generate all of $\D$ this support must generate $N$, since the supports of the simples of $\D$ cover $N$. Dimension four forces $|L|=2$ for $h=1$ or $|L|=8$ for $h=2$. In the latter case $H\subset qLq^{-1}$, forcing $N=qLq^{-1}$ and $r=4$. Hence $|L|=2$.

For an invertible bimodule over a twisted pointed category, the two actions on simples are transitive and their stabilizers are abelian normal subgroups \cite[Theorem~7.9]{GP}. Every abelian normal subgroup of $D_{2r}$ lies in $\langle x\rangle$ for the present $r$. Indeed a normal subgroup containing a reflection contains $x^2$, and commutation with that reflection would give $x^4=1$. In particular $H$ acts freely on the right on the simples of $\mathcal W$. If a left stabilizer has order $n$, there are $|N|/n$ simples. Simple right $H$-modules are in bijection with the free $H$-orbits (induction on an orbit gives its unique simple module), so the module with subgroup $L$ has $|N|/(2n)$ simples. Its rank is also $|N|/|L|$. Hence $n=1$. The component $\mathcal W$ has $|N|$ simples and total squared dimension $|N|$. They are invertible, and powers of the component supply an invertible in every degree. Thus $\mathcal A=\Vect_E^\Omega$ for a group extension of $N$ by $C_m$. The recovered subgroup algebra forces $[\Omega]|_H=0$. In the recovered presentation the chosen generator lies over a double coset $HaH$ of generating degree. By the proof of Lemma~\ref{groups}, its adjoint product generates the category supported on $\gen{H,aHa^{-1}}$. This is the whole neutral category, whose support is $N$. Hence $\gen{s,asa^{-1}}=N$.

Conversely, such an $a$ lies outside $N_E(H)$, and $\langle H,a\rangle$ contains $N$ and surjects onto $E/N$. The normal closure of $H$ equals $N$. Lemma~\ref{groups} now gives a simple tensor generator $X$ of dimension two and $\gen{XX^*}=\C_{\ad}=\Fcat_{\Omega|_N}(N,H)$. The sign representation over the identity double coset gives a nontrivial invertible of $\D$. It fixes the unique simple over $HaH$, since tensoring with it preserves that support. Theorem~\ref{graph} now gives a dihedral graph, and $\FPdim(\D)=2r$ determines its type.

Finally $R$ is intrinsic to $\D=\C_{\ad}$. For odd $r$ the nontrivial sign over $H$ is its only nonunit invertible. For even $r\ge6$ it is the only nonunit invertible fixing every noninvertible simple of $\D$. Indeed the other invertibles occur over $Hx^{r/2}H$ and send $HxH$ to $Hx^{1+r/2}H$, a different double coset. The sign fixes each noninvertible simple by its trivial stabilizer on that double coset. The algebra structure of $R$ is unique up to isomorphism as a subgroup algebra. An equivalence of the unmarked categories thus identifies their pointed duals and the dual subgroup algebra, the internal end of the regular $R$-module in this Morita equivalence. Its support recovers $H$ up to conjugacy. Conversely a group isomorphism matching the data yields a tensor equivalence of the bimodule categories, since $H^2(H,\bbC^\times)=0$. This proves the equivalence test.
\end{proof}

For use as a finite parameter calculation, the groups and the cohomology quotient in Theorem~\ref{dihedral-large} can be obtained without a Brauer--Picard or obstruction computation. Replace the rotation generator by $(asa^{-1})s$, which is primitive by hypothesis. Enumerate $u\in(\mathbb Z/r)^\times$ and $q\in N$, and put
\[
 \phi(x)=x^u,\qquad \phi(s)=xs,\qquad
             \phi^m=\operatorname{Ad}_q,\quad \phi(q)=q.
\]
Retain precisely the pairs satisfying the last two equalities. Form $E$ with relations $ana^{-1}=\phi(n)$ and $a^m=q$. To see sufficiency, divide $N\rtimes_\phi\mathbb Z$ by the central subgroup generated by $q^{-1}a^m$. This gives the normal forms $na^i$ for $0\le i<m$, including the case $m=1$.

The remaining cohomology and orbit calculation uses integer matrices. For a group in this list form the normalized bar groups $B_j$ with bases $[e_1|\cdots|e_j]$, all entries nonidentity. To compute the ordinary group-homology boundary with trivial coefficients, delete the first entry, add the adjacent products with signs $(-1)^i$ for positions $i=1,\ldots,j-1$, and delete the last entry with sign $(-1)^j$. Set symbols containing identity entries equal to zero. The admissible cohomology group is the character group of
\[
     \ker(\partial_3:B_3\to B_2)\big/
       \big(\partial_4 B_4+\mathbb Z[s|s|s]\big).
\]
Indeed $\bbC^\times$ is divisible, so $H^3(E,\bbC^\times)$ is the dual of $H_3(E,\mathbb Z)$, and $[s|s|s]$ represents the generator from $H_3(H,\mathbb Z)=C_2$. Smith reduction thus computes all parameters for specified $r,m$. Isomorphisms between presentations can be enumerated by sending $s$ to $s'$ after inner conjugation, $x$ to a primitive rotation, and $a$ to $n(a')^w$ for $n\in N'$ and $w$ a unit modulo $m$, and testing the relations. For $m=1$ take $w=1$. The rotation subgroup is characteristic in $N$ for $r>2$, and $N$ is the normal closure of $H$, so this tests every isomorphism needed. Its action substitutes group elements in the bar symbols.

\begin{corollary}\label{odd-dihedral}
For odd $r\ge3$ the dihedral parameters have the following smaller description. Take an abelian group $T$ with an element $s$ of order two, $T/\langle s\rangle=C_m$, and a homomorphism $\alpha:T\to(\mathbb Z/r)^\times$ with $\alpha(s)=-1$. The remaining data are
\[
 k\in(\mathbb Z/r)^{\alpha^2},\qquad
 \beta\in\ker\!\big(H^4(T,\mathbb Z)\to H^4(\langle s\rangle,\mathbb Z)\big),
\]
where $(\mathbb Z/r)^{\alpha^2}=\{k:\alpha(d)^2 k=k\text{ for all }d\in T\}$. Identify data by isomorphisms of $(T,s,\alpha)$ acting by pullback on $\beta$, and by multiplication by squares of units modulo $r$ on $k$.
\end{corollary}
\begin{proof}
In Theorem~\ref{dihedral-large}, all reflections of $N$ are conjugate. Thus $T=N_E(H)$ maps onto $E/N$ and its intersection with $N$ is $H$. The group $H$ is central in $T$ and the quotient is cyclic, so $T$ is abelian. Hence $E=C_r\rtimes_\alpha T$. Conversely for a lift $d$ of a cyclic generator in $T$ one may take $a=x^j d$ with $2j=1\bmod r$, so that $asa^{-1}=xs$. The subgroups $C_r$ and $T$ are recovered from $(E,H)$, giving the asserted action of isomorphisms.

For $C_r\to E\to T$, $H^p(T,H^2(C_r,\mathbb Z))=0$ for all $p\ge0$ since the central involution $s$ acts as $-1$ on the odd-order module, which has zero invariants and zero higher $H$-cohomology. The total-degree-four terms are therefore $H^4(T,\mathbb Z)$ and $(\mathbb Z/r)^{\alpha^2}$. The only possible outgoing differential from the latter after the zero degree-two row has target on the bottom row, where inflation is injective by the section $T\subset E$. Both terms survive. Restriction to this section splits the filtration, and restriction to $C_r$ identifies its complementary subgroup with the indicated invariants. These restriction maps are natural, giving the independent actions in the statement.

Explicitly, choose $d$ lifting a generator and write $d^m=s^e$, $e=0,1$. If $e=1$, $T=C_{2m}$ and $\beta$ is an even residue modulo $2m$. If $e=0$, $T=C_2\times C_m$ and $\beta=B y^2+Dxy$, where $x,y$ here denote the first Chern classes of the two standard characters, $B\in\mathbb Z/m$ and $D\in\mathbb Z/\gcd(2,m)$. The equivalences are obtained by $s\mapsto s'$, $d\mapsto(s')^h(d')^w$ subject to the group relations and compatibility with $\alpha$. Pullback of characters computes the action on $\beta$.
\end{proof}

\smallskip\noindent\emph{Odd rotation order and grading order two.}
Let $r\ge3$ be odd, let $h$ be the number of distinct primes dividing $r$, and set $\delta_r=1$ if every such prime is $1\bmod 4$, and $\delta_r=0$ otherwise. Under \eqref{hyp}, the number of unmarked tensor classes in the $\tD_{r+2}$ branch at $m=2$ is
\begin{equation}\label{prime-dihedral-count}
                  2^{h-1}\bigl(4S(r)+2\delta_r\bigr),
       \qquad S(r)=\prod_{p^a\parallel r}(1+2a).
\end{equation}
To see this, apply Corollary~\ref{odd-dihedral}. When $T=C_2^2$, the value $u=\alpha(d)$ on a lift $d$ of the nonidentity quotient element satisfies $u^2=1\bmod r$. The two lifts give $u$ and $-u$. There are two choices of root at each odd prime power, hence $2^{h-1}$ pairs by the Chinese remainder theorem. For a fixed root representative, the only automorphism of $(T,s,\alpha)$ is the identity, since replacing $d$ by $sd$ changes $u$. The class $k$ has $S(r)$ possible square-unit orbits, and the kernel for $\beta$ has four elements by the preceding cohomology calculation. This accounts for $2^{h-1}4S(r)$ classes.

When $T=C_4$, the lift satisfies $d^2=s$, so $u^2=-1\bmod r$. The cyclicity of the unit group of an odd prime power shows that there are two roots at each prime power precisely when $\delta_r=1$. Inversion of $d$ identifies $u$ with $-u$ and acts trivially on the two allowed even classes $\beta\in\mathbb Z/4$. The relation $k=u^2 k=-k$ forces $k=0$. This gives $2^h\delta_r$ further classes. In particular \eqref{prime-dihedral-count} recovers $12$ or $14$ classes at an odd prime according as it is $3$ or $1\bmod4$.

For $m=1$ these results give exactly one category per square-unit orbit in $\mathbb Z/r$ for odd $r\ge3$. For even $r\ge4$ a putative simple tensor generator of dimension two in $\Fcat_\omega(N,H)$ is supported on $HaH$ with $a\notin N_N(H)$. Since $s$ and $asa^{-1}$ have the same reflection parity, they generate a proper subgroup of $N$, whereas at $m=1$ the support of $\gen{XX^*}=\C_{\ad}=\C$ must be all of $N$. This contradicts the support computation in Lemma~\ref{groups}, including for $r=4$. For $r=2$ the neutral category itself is pointed. None of the three exceptional regular modules has an admissible simple. The bases $\Rep(A_4)$ and $\Rep(A_5)$ have no two-dimensional simple, and the two-dimensional simple of $\Rep(S_4)$ factors through $S_3$. These observations exhaust the case of trivial universal grading.

\subsection{Pointed neutral categories of dimension four}
We first treat $r=2$, when the neutral category has dimension four. The cases $m=2,3$ will also determine which equivalences lift to larger grading groups.

\begin{example}[The $\tD_4$ case with $m=2$]\label{ty}
The odd component has dimension four and contains $X$ of dimension two. It therefore has a single simple object, necessarily self-dual. The fusion rules are $gX=Xg=X$ and $X^2=\bigoplus_{g\in H}g$ for $H=G[X]$. The Tambara--Yamagami classification gives $\operatorname{TY}(H,\chi,\tau)$ with $H=C_4$ or $C_2^2$, a nondegenerate symmetric bicharacter $\chi$ up to isometry, and $\tau=\pm1/2$ \cite{TY}. For $C_4$ a generator $g$ has $\chi(g,g)=\mathrm{i}$ or $-\mathrm{i}$. For $C_2^2$ the two choices are the alternating and the nonalternating nondegenerate symmetric forms over $\mathbb F_2$. Altogether this gives eight tensor-equivalence classes.
\end{example}

For $r=2$ write $\D=\Vect_A$ with $A=C_4$ or $C_2^2$, and $J=A\oplus\widehat A$. Identify $\BrPic(\D)$ with the isometry group of $Q(a,\chi)=\chi(a)$ \cite{H}. The regular module has Lagrangian $L=0\oplus\widehat A$. Admissibility is equivalent to $L\cap bL=0$. This test can be made before constructing an extension. The underlying left module of $b$ is indecomposable, so $A$ is transitive on its simples. If $B$ is the stabilizer of a simple $x$, rigidity in the module category gives
\[
  E_x\simeq\bigoplus_{a\in B}a,\qquad
  \operatorname{rank}(\M_b)=[A:B]=|L\cap bL|.
\]
Here $\M_b$ denotes this left module. The last equality is the pointed rank formula \cite[Prop.~10.8]{H}. Equivalently, the character kernel of the Lagrangian of the module on $B$ is $B^\perp$. Thus admissibility is equivalent to $B=A$, or rank one. Base changes act by conjugation by the stabilizer of $L$.

For $A=C_4$, the primitive isotropic elements in $(\mathbb Z/4)^2$ lie on the two axes, so the admissible classes are the two involutions $b=\pm\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. Put $m=2n$. For either sign $H^2(C_m,J)$ and $H^3(C_m,J)$ are cyclic of order $\gcd(4,n)$. Indeed $1+b$ maps onto $J^b\simeq C_4$, its kernel is $(b-1)J$, and the norm is $n(1+b)$. Each involution is realized at period two by a Tambara--Yamagami category and in every multiple by pullback. Thus $O_3=0$ even when the obstruction group is nonzero.

For $A=C_2^2$, Table~\ref{tab:small-orbits} gives all admissible orbits under the stabilizer of the regular plane $L=0\oplus\widehat A$. A column in $\mathbb F_2^4$ is encoded by its four binary digits, least significant first. We list the four columns of $b$, its order $d$, the fixed-space dimension $f=\dim\ker(1-b)$ and the rank $h$ of $1+b+\cdots+b^{d-1}$. The last two columns count the $b$-invariant Lagrangian planes $W$ and give the multiset of intersection sizes $|W\cap L|$.

\begin{table}[htbp]
\centering
\caption{Admissible orbits and invariant Lagrangian planes for $A=C_2^2$.}\label{tab:small-orbits}
\begin{tabular}{@{}lrrrrcl@{}}
\toprule
$b$ & Orbit size & $d$ & $f$ & $h$ & Fixed planes & $|W\cap L|$\\
\midrule
$(1,2,6,9)$   &2&2&2&2&4&$(1,2,2,2)$\\
$(1,3,15,9)$  &6&2&2&2&2&$(1,2)$\\
$(2,3,15,6)$  &4&6&0&0&1&$(1)$\\
$(4,8,9,6)$   &6&6&0&0&1&$(2)$\\
$(4,12,15,6)$ &4&3&2&2&0&$\varnothing$\\
$(8,4,6,9)$   &2&3&0&0&3&$(2,2,2)$\\
\bottomrule
\end{tabular}
\end{table}

For reproducibility, enumerate the ordered independent columns $v_1,\dots,v_4$ of $\mathbb F_2^4$, retaining $Q(Mw)=Q(w)$ on the sixteen vectors, with $Q(w)=w_1w_3+w_2w_4$ in additive notation. Among the $72$ matrices, $12$ stabilize $L=\langle4,8\rangle$ and $24$ have $ML\cap L=0$. For each least lexicographic unused transverse matrix remove its conjugates by the twelve stabilizer matrices, compute its order by multiplication, and row-reduce $1-b$ and the norm. For the last two columns, enumerate the planes spanned by independent $v,w$ with $Q(v)=Q(w)=Q(v+w)=0$ and retain the planes fixed by the given matrix. Every inverse belongs to the same orbit. If $m=dn$, both $H^2(C_m,J)$ and $H^3(C_m,J)$ have dimension $f-h$ for odd $n$ and $f$ for even $n$. This follows from the cyclic resolution and the norm $n(1+\cdots+b^{d-1})$. At minimal period the obstruction group is zero in all six rows. Pullback shows that $O_3$ always vanishes. The scalar obstruction vanishes as well.

\subsection{Lifting equivalences from the minimal period}
\begin{lemma}\label{jl}
At $m=3$ the $\tD_4$ branch consists of the six categorifications of $R_{3,C_2^2}$, three of them nongroup-theoretical. Each order-three row gives three classes. At $m=2$ each of the four involutive rows gives two classes.

In either case every marked extension in a row $b$ admits a tensor autoequivalence inducing any prescribed base change $k$ and regrading $v\in\mathsf U(m)$ satisfying $kbk^{-1}=b^v$ in $\BrPic(\D)$.
\end{lemma}
\begin{proof}
At $m=3$ the only possibilities are the last two rows of Table~\ref{tab:small-orbits}, as the period must divide three. Both nonzero components have rank one by transversality and duality. Write $A=C_2^2$ and let $x,y$ be their simples. Their dimensions are two. The grading, dimensions and rigidity give
\[
  y=x^*,\quad x^2=2y,\quad y^2=2x,\quad
  xy=yx=\bigoplus_{g\in A}g,\quad gx=xg=x,\quad gy=yg=y
      \quad(g\in A).
\]
These are the rules of $R_{3,A}$ in \cite[Definition~1.3]{JL}. Conversely, in every categorification of these rules $x$ generates and $\gen{xx^*}$ is the pointed subcategory on $A$. Degrees $0,1,2$ on $A,x,y$ give a faithful grading. Its neutral component is exactly the adjoint subcategory, since it contains all simple adjoint products and is generated by $xx^*$. It is tensor equivalent to $\Vect_A$ because the rank-one module on $x$ trivializes its associator as in Theorem~\ref{struct}. This verifies the hypotheses for every categorification. The nongroup-theoretical categories of Jordan and Larson at $p=3,q=2$ have neutral component $\Vect_A$ and a rank-one generating component, so they all occur here \cite[Theorem~1.1, Sec.~4 and Lemma~6.1]{JL}. Their count $(p^2-p)/2=3$ exhausts the nongroup-theoretical \emph{integral} categories of dimension twelve.

For each row choose one representative and identify the neutral category and the grading accordingly. The disjoint union of the two sets of marked classes maps onto the set of unmarked classes. Each set has at most three elements, since $H^2(C_3,J)=0$ and $|H^3(C_3,\bbC^\times)|=3$. By \cite[Theorem~1.4]{JL} the target has $3(2/2+1)=6$ elements. The surjection is therefore a bijection.

At $m=2$ the same argument uses the two involutions for $A=C_4$ and the two involutive rows of Table~\ref{tab:small-orbits}. The product class is unique in each, and there are at most two scalar choices per row. Example~\ref{ty} gives eight distinct categories, so the analogous surjection is a bijection as well.

A compatible pair $(k,v)$ changes the markings within the set for the chosen representative and leaves the underlying category unchanged. Injectivity of the forgetful map forces the resulting marked class to equal the initial one. A marked equivalence realizing this equality gives the asserted lift. This argument supplies individual lifts and makes no choice of a group action.
\end{proof}

\smallskip\noindent\emph{Passage to a multiple of the period.}
Let $d=2$ or $3$ be the period and $\pi:C_m\to C_d$ the quotient sending $\bar1$ to $\bar1$. Choose one marked origin $\mathcal A$ at period $d$ in the row under consideration. Pull it back by taking a copy of $\mathcal A_{\pi(i)}$ at each $i\in C_m$. For any compatible pair $(k,u)$ at $m$, Lemma~\ref{jl} gives an equivalence $F$ at $d$ inducing $(k,u\bmod d)$. On the pullback it acts by
\[
                   (V,i)\longmapsto(F(V),ui)
\]
with the tensorator of $F$. The equality $\pi(ui)=(u\bmod d)\pi(i)$ makes this a tensor autoequivalence of the chosen origin at order $m$.

Suppose $H^1(C_m,J)=H^2(C_m,J)=0$. The product is unique up to equivalence. A change of component functors preserving this product has classes given by a $1$-cocycle. Each such cocycle is principal and can be removed by inner conjugation, as in the inversion row of Theorem~\ref{solv-exceptional}. The remaining marked comparisons are scalar coboundaries. Every unit $u$ has an allowable partner $k$ because $u\equiv\pm1\bmod d$ and each inverse lies in the same base orbit. Hence the unmarked parameter for this row is $\mathcal Q(m)$.

For odd $m$ the positive-degree cohomology with coefficients in $J$ vanishes by coprimality. In the $\tD_4$ branch this leaves precisely the two order-three rows when $3\mid m$, giving $2S(m)$ classes, and none otherwise. For every multiple $m$ of three the order-three row with zero fixed space contributes $\mathcal Q(m)$, since $b-1$ is invertible on $J$. For an involutive row with $m=2n$ and $n$ odd, the norm has image $J^b$ and kernel $(b-1)J$, by the table and the cyclic-base calculation. This gives $\mathcal Q(m)$ for each involutive row, including when $3\mid m$.

Only the chosen origin and its equivalences need to be pulled back. The scalar twists are taken over $C_m$. Indeed if $u_e$ denotes the first Chern class of the standard character of $C_e$, then
\[
                  \pi^*u_d=(m/d)u_m,\qquad
                  \pi^*(u_d^2)=(m/d)^2u_m^2 .
\]
For $d=3$ and $m=9$ the inflation on scalar third cohomology is zero. Each row nevertheless contributes $S(9)=5$ classes, giving ten in all.

\subsection{Pointed Morita partners for the small diagrams}

For $r=4$ we show that the four classes in Proposition~\ref{dihedral-classes} give pairwise tensor-inequivalent neutral categories. Each has four invertibles and one simple $Y$ of dimension two over $HxH$ in $D_8$. Label $k\in\mathbb Z/4$ by the cyclic cocycle evaluation $\pi_{-4}(x)=\mathrm{i}^k$ with $\pi$ computed from $\omega^{-1}$ in the convention of \cite{SI}. The stabilizer of $xH$ in $H$ is trivial, so the indicator formula \cite[Theorem~4.2]{SI} sums over $xH=\{x,xs\}$ with the condition that the power is one. The reflection restriction is trivial. Consequently
\[
                        \nu_2(Y)=1,\qquad \nu_4(Y)=1+\mathrm{i}^k .
\]
Cyclic evaluation at the order of the element is invariant under changing a cocycle by a coboundary, so one may use an adapted representative in this calculation. These indicators distinguish the four neutral categories. Their fusion rules are Tambara--Yamagami rules. For odd $k$ the invertible group must be $C_4$, since for $C_2^2$ all the bicharacter values are real and the standard Tambara--Yamagami associators are real, giving real indicators (equivalently use the Gauss-sum formula \cite{ShTY}).

For odd $k$ Theorem~\ref{dihedral-large} and its integer-matrix parameter calculation apply also at $r=4$, with the extra restriction that $[\Omega]|_{\langle x\rangle}$ have order four. To see this, the case $L=N$ in its proof would trivialize $\omega$ on $N$, which is impossible here. Any abelian normal stabilizer intersecting $H$ nontrivially contains both $s$ and $x^2$. The restricted associator on a simple stabilizer of a pointed module must be a coboundary. But $[\omega]$ on $\langle x^2\rangle$ is nonzero for odd $k$, by restriction from $C_4$. Thus the right $H$-action on the bimodule category is again free and the proof gives a pointed extension. In the recovery of $R$, its nontrivial summand is intrinsic as the unique involution of the cyclic group of invertibles. The even values of $k$ require a different choice or characterization of the pointed partner, which we give next.

\smallskip\noindent\emph{Distinguishing the pointed partner.}

An indecomposable module category with pointed dual determines a Lagrangian subcategory of the center. After transport to the pointed partner $\Vect_Q^\omega$, this is the canonical $\Rep(Q)$. A braided autoequivalence preserving $\Rep(Q)$ preserves its regular algebra $\operatorname{Fun}(Q)$, since the only transitive $Q$-set of size $|Q|$ is the regular one. By \cite[Theorem~3.3 and Proposition~4.5]{MN} its stabilizer is the image of induction from tensor autoequivalences of the pointed partner, hence consists of bimodules that are regular as left modules. If the grading homomorphism preserves the Lagrangian, every transported component has regular underlying left module and contains an invertible. The transported extension is therefore pointed. When the neutral category and the cyclic image determine the Lagrangian intrinsically, this construction passes to unmarked tensor equivalence.

Concretely, let $\mathcal M$ be the neutral module category and take the dual on $\C\boxtimes_{\D}\mathcal M$. Equivalent internal-end presentations give equivalent induced modules. To recover $\C$ from the resulting pointed category $\Vect_E^\Omega$, one specifies a subgroup $B\le E$ and a trivialization $\mu$ of $\Omega|_B$ \cite[Secs.~7.4 and~9.7]{EGNO}.

We spell out why the distinguished subgroup data survive this change of Morita partner. A Lagrangian subcategory as above specifies a Lagrangian \emph{algebra} up to isomorphism, namely its regular function algebra. The correspondence in \cite[Prop.~4.8 and Remark~4.9]{DMNO} recovers the equivalence class of $\mathcal M$ from this algebra. Thus a tensor equivalence carrying the selected Lagrangian to the selected Lagrangian transports the neutral modules. It also transports their inductions, matching the summands $\C_i\boxtimes_{\D}\mathcal M$ up to the induced regrading. Taking module endofunctors and the corresponding dual module now gives an equivalence of the pointed partners with their distinguished modules, preserving the neutral pointed part.

More concretely, one may use an internal end $R$ of a simple of $\mathcal M$ in $\D$. The induced category is $\Mod_{\C}(R)$ and its partner is $\Bimod_{\C}(R)$, graded by the degrees of underlying objects. The distinguished module over this partner is the category of left $R$-modules in $\C$, with its neutral summand the left $R$-modules in $\D$. A simple of this summand determines $(B,\mu)$ by its internal end. Changing that simple translates it by a neutral invertible, since the neutral module is indecomposable over the neutral pointed category. This conjugates the stabilizer and transports the entire algebra. Conversely an equivalence of pointed partners carrying these algebras to one another identifies their bimodule categories by double Morita duality.

To compare presentations with subgroup $B\le E$, we use the relative class of the associator $\Omega$ on $E$ together with its trivialization $\mu$ on $B$. Write all cohomology groups in the next display with coefficients $\bbC^\times$ and trivial action. The exact sequence of the pair gives
\begin{equation}\label{relative-fiber}
 H^2(E)\xrightarrow{\mathrm{res}}H^2(B)\longrightarrow H^3(E,B)
          \longrightarrow H^3(E)\xrightarrow{\mathrm{res}}H^3(B).
\end{equation}
For each absolute class $[\Omega]$ with trivial restriction, its relative lifts form a torsor for $\operatorname{coker}(H^2(E)\to H^2(B))$. Indeed two trivializations differ by a $2$-cocycle on $B$, and a change by the restriction of a $2$-cocycle on $E$ represents the same lift. This describes the fiber for a fixed group pair. One then takes the orbits under isomorphisms of the pairs, allowing conjugation of the distinguished subgroup and transporting the whole relative class. In Proposition~\ref{small-eight} we shall prove that the relevant relative lift is unique. We keep the relative class in Proposition~\ref{four-walls}.

In particular one can enumerate isomorphisms $f:E\to E'$ carrying $B$ onto $B'$ exactly, allowing the changes of grading specified in each case. If a conjugation is needed, first compose with the inner tensor equivalence given by a homogeneous line. Its tensorator must be included. In terms of a normalized tensorator $\alpha(g,h)$ directed from $F(g)F(h)$ to $F(gh)$, equality of the relative classes means
\[
 d\alpha=\Omega/(f^*\Omega'),\qquad
 f^*\mu'=\mu\,(\alpha|_B)\,d\eta
\]
for a $1$-cochain $\eta$ on $B$. The first equation is the functor pentagon. The second expresses the algebra isomorphism after rescaling homogeneous lines. This proves sufficiency as well as necessity whenever the chosen Lagrangian is preserved.

\begin{proposition}\label{small-eight}
For $r=4$ and $k=2$ use the triples of Theorem~\ref{dihedral-large} with $N=D_8$ and rotation restriction $k=2$. For $r=4$ and $k=0$ take the following data.
\begin{enumerate}
\item Choose a group extension $1\to V\to E\to C_m\to1$ with $V=\mathbb F_2^3$ and a plane $B\le V$.
\item Choose $[\Omega]\in H^3(E,\bbC^\times)$ such that in some coordinates on $V$,
\[
 [\Omega|_V]=[\nu],\qquad \nu(v,w,z)=(-1)^{v_0w_1z_2},
       \qquad (1,1,1)\notin B.
\]
\item Conjugation by a lift of a cyclic generator moves $B$ to a different plane.
\end{enumerate}
The category is $\Fcat_{\Omega,\mu}(E,B)$ for any trivialization $\mu$ of $\Omega|_B$. Two data sets give tensor-equivalent categories exactly when a group isomorphism carries $B$ to $B'$ up to conjugacy and pulls $[\Omega']$ back to $[\Omega]$. For $r=2$ with $\D=\Vect_{C_4}$ use the triples of Theorem~\ref{dihedral-large} with $N=C_2^2$ and the nonzero rotation restriction of Proposition~\ref{dihedral-classes}.
\end{proposition}
\begin{proof}
For $r=4,k=2$ the indicators $(1,0)$ identify the neutral category with the Kac--Paljutkin representation category $\mathcal K$. Indeed among the four positive Tambara--Yamagami choices on groups of order four, the standard indicator computation gives fourth indicators $1\pm\mathrm{i}$ on $C_4$, $2$ on the alternating form on $C_2^2$, and $0$ on its nonalternating form \cite{ShTY}. The latter is $\mathcal K$ \cite[Sec.~6.4]{MN}. In the subgroup calculation in Theorem~\ref{dihedral-large} the option $L=N$ is excluded by the nonzero $\omega$. The other option is a reflection of opposite parity to $s$. Such reflections form a single conjugacy class and have trivial multiplier. Thus there is one admissible underlying left module. The realization from Proposition~\ref{dihedral-classes} gives a bimodule on it which fixes the pointed partner coming from $H$, since its transported extension is pointed. All the other bimodules with this left module differ by a base autoequivalence. Both Lagrangians of $\mathcal Z(\mathcal K)$ are fixed individually by such autoequivalences. They can be distinguished because one contains a two-dimensional simple with underlying object containing the unit, while the other has its two-dimensional simple supported on the other two invertibles \cite[Lemma~6.24 and proof]{MN}. Both have precisely one two-dimensional simple. Hence every admissible bimodule fixes the chosen pointed partner. Choose it once in the standard model $\Fcat_\omega(N,H)$. The neutral data here have a single isomorphism class up to cochain changes, by the rotation and reflection tests and $H^2(H,\bbC^\times)=0$. Two identifications with the standard neutral model differ by a tensor autoequivalence of $\mathcal K$, so both select the same Lagrangian. The preceding Morita argument proves the assertion, including the equivalence relation.

For $k=0$ we have $\D\simeq\Rep(D_8)$. To see this, for a split group $T\rtimes H$ with $T$ abelian and trivial cocycles, restrict an $H$-bimodule to the homogeneous spaces over $T$. The two actions give the conjugation action of $H$ there, and the right action reconstructs all other homogeneous spaces. The balanced tensor product over the subgroup algebra restricts to the graded tensor product on $T$, since the intervening $H$-factor can be moved across the tensor sign. Thus
\begin{equation}\label{split}
  \Fcat_1(T\rtimes H,H)\simeq(\Vect_T)^H\simeq\Rep(\widehat T\rtimes H).
\end{equation}
The last equivalence identifies a grading with the weight spaces for $\widehat T$. Apply this to $T=C_4$ with $H=C_2$ acting by inversion. This category is Morita equivalent to $\Vect_V^\nu$. In this partner the pointed subcategory of the center is exactly the Lagrangian $\Rep(V)$, because contraction with the nonzero alternating $3$-form of $\nu$ is injective \cite[Secs.~4.1,~6.2]{MN}. Hence this pointed partner is preserved by every element of the Brauer--Picard group. The neutral module recovering $\D$ from it is supported on a plane $B$ since subgroups of order at most two give pointed duals, and $\nu|_V$ is nontrivial. Write $d=(1,1,1)$. The polynomial description in \cite[Prop.~5.6 and the proof of Prop.~6.12]{MN} detects $[\nu]$ by its cyclic restrictions. Its value at $v$ is $v_0v_1v_2$, which is nonzero precisely at $d$. On a plane, evaluation is still injective on cohomology, since the three monomials $x^3,x^2y, y^3$ give independent functions on the three nonzero vectors. Thus $[\nu|_B]=0$ exactly when $d\notin B$. The stabilizer of $d$ preserves the class and acts transitively on the planes complementary to $\gen d$, since a basis of each plane extends to a basis of $V$ by adjoining $d$. Each alternating form on a plane extends to $V$, so $H^2(V,\bbC^\times)\to H^2(B,\bbC^\times)$ is onto. By \eqref{relative-fiber} all these choices give the same neutral category.

\smallskip\noindent\emph{Uniqueness of the global relative lift.}
We prove surjectivity with $E$ in place of $V$. Since $[\nu]$ is restricted from $E$, conjugation by $E$ preserves $[\nu]$ and therefore fixes its unique nonzero evaluation point $d$. Thus $d\in Z(E)$. Extending a $2$-cochain from $V$ to $E$ allows us to choose a representative $\Omega$ with $\Omega|_V=\nu$. The central element $d$ defines the $2$-cocycle \cite[(22)--(23)]{MN}
\[
        \beta_d(v,w)=
        \frac{\Omega(d,v,w)\Omega(v,w,d)}{\Omega(v,d,w)}
          \qquad(v,w\in E).
\]
For $v,w\in V$, inserting $\nu$ gives
\[
 \frac{\beta_d(v,w)}{\beta_d(w,v)}
 =(-1)^{v_1w_2+v_0w_1+v_0w_2+w_1v_2+w_0v_1+w_0v_2}
 =(-1)^{\det(d,v,w)} .
\]
For a basis $v,w$ of $B$ this is $-1$. Hence the restriction of $[\beta_d]$ generates $H^2(B,\bbC^\times)\simeq C_2$. By \eqref{relative-fiber} each allowed absolute class has a unique relative lift. This proves independence of the choice of $\mu$ and reduces the equivalence relation to pullback of the absolute class together with transport of the subgroup.

\smallskip\noindent\emph{Admissibility.}
If $a$ fixes the plane, the support of $XX^*$ for a simple over $BaB$ lies in $B$ and cannot generate $\D$. Otherwise $B\cap aBa^{-1}$ has order two and $BaB=Va$. It has two simples of dimension two, corresponding to the two projective characters of this intersection. The four characters over $B$ act on them by restriction, so precisely two characters fix a chosen simple. Its internal end has these two invertible summands of multiplicity one and the unique two-dimensional simple of $\D$. The square of that simple contains every invertible, proving admissibility. This proves both necessity and sufficiency. The pointed Lagrangian is intrinsic, so the equivalence test follows. The subgroup $V$ in these data is recovered as the normal closure of $B$, since two different planes span it.

Finally for $\Vect_{C_4}$ the center has metric group $C_4\oplus\widehat C_4$. Its subgroup of elements of order dividing two is Lagrangian, elementary abelian and characteristic. Its pointed partner has group $N=C_2^2$. The model of Proposition~\ref{dihedral-classes} at $r=2,k=0$ is $\Vect_{C_2^2}$, so the other class must give $\Vect_{C_4}$ by Theorem~\ref{struct} and realization of both possibilities. The pointed partner in this model corresponds to an elementary abelian Lagrangian, necessarily the characteristic one just identified. Hence every extension transports to a pointed category, and the double-coset criterion and recovery of the canonical module give exactly the stated parameters. The element $x$ in the group presentation for $r=2$ is fixed by the grading action because it is the unique nonzero element of $N$ on whose cyclic subgroup the restricted class is nontrivial.
\end{proof}

\begin{proposition}\label{four-walls}
For $\D=\Vect_{\mathbb F_2^2}$ the four orbits of periods two and six in the matrix table have the following finite group parametrization. Take $N=\mathbb F_2^2$ normal in $E$ with cyclic quotient $C_m$, a subgroup $B\le N$, and relative data $(\Omega,\mu)$ on $(E,B)$ with $[\Omega]|_N=0$. Choose a cochain on $E$ making $\Omega|_N=1$ and transport $\mu$ by the same gauge change. With $\mu$ denoting the resulting $2$-cocycle on $B$, put $\operatorname{alt}(\mu)(v,w)=\mu(v,w)\mu(w,v)^{-1}$. In $N\oplus\widehat N$ set
\[
 P=0\oplus\widehat N,\qquad
 L_B=\{(v,\chi):v\in B,\ \chi|_B=\operatorname{alt}(\mu)(v,-)\}.
\]
For a lift $a$ of a cyclic generator let $M$ be the orthogonal map induced by conjugation by the invertible $\delta_a$ in $\Vect_E^\Omega$ on the neutral pointed category. Retain the data when $M$ has order two or six, $ML_B\cap L_B=0$, and $P$ is the unique fixed Lagrangian plane minimizing $|P\cap L_B|$ among all fixed planes. Use group isomorphisms preserving $N,B$ up to simultaneous conjugacy, and the relative cohomology class. These orbits classify the four rows up to tensor equivalence.
\end{proposition}
\begin{proof}
In the four period-two and period-six rows of Table~\ref{tab:small-orbits}, the fixed-plane counts are $4,2,1,1$. In each row precisely one fixed plane minimizes its intersection with $L$. The four minimum intersection sizes, in table order, are $1,1,1,2$. This selects a plane using only the regular plane and the cyclic image $\langle b\rangle$. All six planes are in the same orthogonal-group orbit (equivalently enumerate the images of $L$ under the $72$ matrices). Any corresponding pointed partner is therefore equivalent to $\Vect_{\mathbb F_2^2}$ with trivial associator. After transport, $P$ is its regular plane and $L_B$ records the original neutral module. The definition of $L_B$ gives
\[
            P\cap L_B=0\oplus B^\perp,\qquad |P\cap L_B|=4/|B|.
\]
Consequently the four rows require subgroup orders $4,4,4,2$, respectively. Conversely any $B$ and $\mu$ here give a neutral dual equivalent to $\Vect_{\mathbb F_2^2}$. To see this, use a complement to $B$ in $N$, extending any alternating form on $B$ to remove its cocycle by a tensor autoequivalence of $\Vect_N$. The displayed intersection condition is exactly rank one of the generating module, now read relative to $L_B$. Its component generates by Theorem~\ref{eno}. The intrinsic choice of plane proves that the group-data comparison detects all equivalences. Here $N$ is the neutral group of the transported universal grading, so is part of the isomorphism test even when $B=N$.

For an explicit matrix test write $\sigma(v)=ava^{-1}$. In the gauge above the tensorator of conjugation, or its inverse according to the convention for transport, is represented by
\[
 f(v,w)=\frac{\Omega(a,v,w)\Omega(\sigma v,\sigma w,a)}
                       {\Omega(\sigma v,a,w)} .
\]
Indeed this compares the two ways of moving $\delta_a$ past $\delta_v\delta_w$ using three associators. The map sends $(v,\chi)$ to $(\sigma v,(\chi\,\operatorname{alt}(f)(v,-))\circ\sigma^{-1})$. The alternating values have order at most two, so inversion of this tensorator convention has no effect. Changing the gauge conjugates the two planes and the map simultaneously. Testing every generator of the quotient, or fixing one once a successful generator is found, gives the same test here since units are $\pm1$ modulo the indicated periods and $b^{-1}$ gives the same transversality condition.
\end{proof}

\smallskip\noindent\emph{The remaining period-three row.}
The row with no fixed vectors was settled after Lemma~\ref{jl}. For $b=(4,12,15,6)$ the fixed lines have nontrivial self-braidings. These lead to an extra scalar identification at even grading orders.

\begin{theorem}\label{triality}
In the row $b=(4,12,15,6)$ write $m=n\ell$, with $n$ odd, $3\mid n$ and $\ell$ a power of two. For product label zero the parameter is $a\in\mathbb Z/m$ up to the square action. If $\ell>1$, the nonzero product labels together contribute one further family parametrized by
\[
 \mathcal Q(n)\times (\mathsf U(\ell)/\mathsf U(\ell)^2).
\]
There are no further identifications between these families.
\end{theorem}
\begin{proof}
Put $F=J^b$. The nonzero vectors of $F$ are $7,10,13$ and each has $Q=1$ in additive notation. Write $f=(a_f,\chi_f)$ so its self-braiding is $-1$ for $f\ne0$. The polar pairing $\chi_f(a_t)\chi_t(a_f)$ on $F$ is nondegenerate. The order-three action splits $J=F\oplus (b-1)J$ and $b-1$ is invertible on the second summand. Thus $H^2(C_m,J)=F/mF$ and $H^1(C_m,J)=F[m]$. Here $F[m]=\{v\in F:mv=0\}$. The centralizer of $b$ among the twelve matrices stabilizing the regular plane permutes the three nonzero fixed vectors transitively. In fact, enumerating the stabilizer matrices commuting with $b$ as in Table~\ref{tab:small-orbits} gives the permutations $1,(7\,10\,13),(7\,13\,10)$ on $F$. Also $b^{-1}$ is base-conjugate to $b$.

Choose any of the three marked period-three origins for this row. Every compatible base change and regrading at period three lifts to it by Lemma~\ref{jl}. Each $f\in F$ lifts to a central line $L_f$ of the origin. As in the proof of Theorem~\ref{solv-exceptional}, equivariant structures exist since $H^2(C_3,\bbC^\times)=0$, and their ambiguity is $\widehat C_3$. The group of central invertibles in the origin lying over $F$ is abelian, so its $2$-primary part restricts isomorphically to $F$. These lifts are therefore functorial under all the lifted equivalences. They can be multiplied coherently with trivial associator because restriction identifies their braided pointed category with the subgroup $F$ of $\mathcal Z(\Vect_A)$, $A=\mathbb F_2^2$, where the associator is trivial and the braiding on $f,g$ is $\chi_f(a_g)$. Pull the origin and the lifts back along $C_m\to C_3$.

Identify $C_m=C_n\times C_\ell$ and take the projection to $C_3$ through $C_n$. Scalar cohomology restricts isomorphically to the product of the scalar groups of the two factors, by coprimality and the cyclic resolution. For $t=0$, component $1$-cocycles give no scalar translation. Remove the principal cocycles by inner conjugation. Each remaining class has a representative $p:C_m\to F$ that is a homomorphism. On degree $g$ multiply by $L_{p(g)}$. In a product $L_{p(g)}V L_{p(h)}W$ move the second line past $V$ and multiply the two lines in their original order. In a triple product both composites collect the three lines in the same order. Their agreement follows from the half-braiding axiom and associativity of line multiplication, without interchanging any two lines. This proves that only the square action remains. It includes $\ell=1$.

\smallskip\noindent\emph{The associator for a nonzero product class.}
Suppose now $\ell>1$ and $t\ne0$. Represent its product cocycle by $t\,\kappa(i,j)$, where $i,j$ denote the $C_\ell$ coordinates in $[0,\ell-1]$ and $\kappa(i,j)=\lfloor(i+j)/\ell\rfloor$. This gives all product classes since restriction to $C_\ell$ on the trivial summand $F$ is an isomorphism in degree two when the complementary factor has odd order. Use the line insertion and the triple comparison of the proof of Lemma~\ref{central-lines} with $L_t^{\kappa(i,j)}$ in the product. Moving two inserted lines through each other now gives $(-1)^{\kappa(i,j)\kappa(k,h)}$. Correct the associator by
\[
          \exp\!\bigl(\pi\mathrm{i}\,i \kappa(j,k)/\ell\bigr).
\]
To check the sign, put $c(i,j,k)=i\kappa(j,k)$ as an integer cochain. The identities $[i+j]=i+j-\ell\kappa(i,j)$ and $\delta\kappa=0$ give
\[
       (\delta c)(i,j,k,h)=\ell\kappa(i,j)\kappa(k,h).
\]
Thus the correcting scalar has coboundary equal to the sign above. Here $i$ is a degree representative and $\mathrm{i}=\sqrt{-1}$. All further associators are scalar twists. Write $a_{\mathrm{odd}}\in\mathbb Z/n$ and $a_2\in\mathbb Z/\ell$ for their restrictions. There is no product modification on $C_n$, so its scalar changes only by the square action already proved for odd orders.

\smallskip\noindent\emph{A necessary invariant.}
On the $C_\ell$ subgroup the origin is $\Vect_A\boxtimes\Vect_{C_\ell}$. The modified subcategory is pointed. Its group elements are $(v,i)$, with product $(v+w+\kappa(i,j)a_t,[i+j])$, where brackets denote reduction modulo $\ell$. Its scalar associator on $((v,i),(w,j),(y,k))$ is
\[
 \chi_t(v)^{\kappa(j,k)}
       \exp\!\bigl(2\pi\mathrm{i}\,(a_2+\tfrac12)i\kappa(j,k)/\ell\bigr).
\]
This follows by moving the inner inserted line through $v$, and an inverse gives the same character sign. For $d=(v,u)$ with $u$ a unit modulo $\ell$, we have $d^\ell=(a_t,0)$ since $u$ is odd and $\ell$ is even. As $\chi_t(a_t)=-1$, this gives order $2\ell$. Multiplying the associator values on $(d,d^j,d)$ for $0\le j<2\ell$ gives
\[
                   \exp\!\bigl(2\pi\mathrm{i}(2a_2+1)u^2/\ell\bigr).
\]
Indeed $u+[ju]-[(j+1)u]=\ell\kappa([ju],u)$, so the carries sum to $2u$ and the character signs cancel. This evaluation is invariant under scalar coboundaries. At fixed grading, take $u=1$. The value recovers $2a_2+1$ modulo $\ell$, leaving precisely two possible scalar labels, $a_2$ and $a_2+\ell/2$. After regrading, the odd residue changes by a unit square. The evaluation is independent of the choice of lift of the cyclic generator.

\smallskip\noindent\emph{Realizing the twofold ambiguity.}
We next construct the equivalence between the two scalar labels on the $2$-primary subgroup and then lift it to the full grading. By nondegeneracy choose $f\in F$ with $\chi_f(a_t)\chi_t(a_f)=-1$. On the pointed subgroup send $(v,i)$ to $(v+i a_f,i)$. A tensorator between the $a_2$ and $a_2+\ell/2$ associators is
\[
                    \gamma((v,i),(w,j))=\chi_f(w)^i.
\]
Indeed its coboundary is $\chi_f(a_t)^{i\kappa(j,k)}$, and this is the ratio of the displayed associators after applying the object map. Its degreewise bimodule class relative to the identity is $i f$ because the object is translated by $i a_f$ and the ratio of its left and right character constraints is $\chi_f^i$.

On the full category fix $F_{(j,i)}$ to be multiplication by $L_f^i$ in degree $(j,i)\in C_n\times C_\ell$. The assignment $(j,i)\mapsto if$ is a $1$-cocycle, so the two unchanged product systems admit bimodule product isomorphisms for these functors. On $C_n$ the functors and both restricted associators agree with the identity comparison. On $C_\ell$ their bimodule classes are precisely those of the functors with tensorator $\gamma$ computed above. Lemma~\ref{component-defect} thus gives a class $o(F)$ restricting to zero on both factors. Since $n$ and $\ell$ are coprime, restriction
\[
 H^3(C_m,\bbC^\times)\longrightarrow
 H^3(C_n,\bbC^\times)\times H^3(C_\ell,\bbC^\times)
\]
is injective (indeed an isomorphism by cyclic cohomology). Hence these fixed functors extend to a tensor equivalence realizing $a_2\longleftrightarrow a_2+\ell/2$ on the whole category.

\smallskip\noindent\emph{Passing to orbits.}
Every compatible pair of base change $k$ and regrading $u$ lifts on the chosen origin by pullback from Lemma~\ref{jl}. It therefore fixes the zero product class. On $F/mF$ the action on the product labels is induced by $k$ together with the pullback by $u$. Indeed this follows by restricting to $C_\ell$, where the coefficients are trivial and a change of generator multiplies the carry class by $u$. Since $u$ is odd it acts trivially on $F$. Thus zero and nonzero products stay separate. For each transported product, extension theory gives a scalar twist of its chosen representative. For $t\ne0$ restriction to $C_n$ determines the odd scalar and cyclic evaluation determines the even scalar modulo $\ell/2$. The equivalence above accounts for the entire ambiguity. The centralizer acts transitively on nonzero $t$ for either allowed orientation, and units on the two coprime cyclic factors can be prescribed independently. This gives precisely the stated product of orbit sets.
\end{proof}

At $m=6$ the row $b=(4,12,15,6)$ alone contributes nine classes. For $t=0$ all six scalar labels remain distinct. For $t\ne0$ there are three odd-primary labels, and the two values of $a_2$ are identified since $\ell=2$. Their difference restricts nontrivially to $H^3(C_2,\bbC^\times)$, but the equivalence preserves each degree and is the identity on the neutral category. Its component functors of odd $C_2$-degree have class $f\ne0$. This gives the distinction between the two scalar comparisons discussed after Lemma~\ref{component-defect}.

\paragraph{How to enumerate the group parameters.}
For the elementary abelian neutral pointed groups $V$ occurring in Propositions~\ref{small-eight} and~\ref{four-walls}, enumerate $\sigma\in\operatorname{GL}(V)$ with $\sigma^m=1$ and $q\in V^\sigma$, then use $ava^{-1}=\sigma(v)$ and $a^m=q$. The same central-quotient construction as for $D_{2r}$ proves completeness of these presentations. For $r=4,k=0$ compute the absolute group using $H_3(E,\mathbb Z)$ and impose the given restriction on $V$. For Proposition~\ref{four-walls} compute the relative cohomology as the character group of $H_3(E,B;\mathbb Z)$. In degree $j$ use $B_j(E)\oplus B_{j-1}(B)$ with boundary $(c,d)\mapsto(\partial c+\iota d,-\partial d)$, where $\iota$ is induced by inclusion. Smith normal form computes the group, the restriction tests, and the pullbacks under isomorphisms. For the relative test retain the subgroup trivialization when extracting cocycle representatives. Group isomorphisms are enumerated by a linear map on $V$ and a lift of a generator of the cyclic quotient satisfying the relations. These operations give a finite enumeration for fixed rank parameter and grading order.

\subsection{Classification of the solvable branches}
\begin{theorem}[Solvable classification]\label{complete-solv}
Assume \eqref{hyp}. The following parameters exhaust the solvable categories up to $\bbC$-linear tensor equivalence.
\begin{enumerate}
\item For the tetrahedral and octahedral graphs use Theorem~\ref{solv-exceptional}.
\item For the dihedral graph $\tD_{r+2}$ with $r=3$ or $r\ge5$ use Theorem~\ref{dihedral-large}. For odd $r$ one may equivalently use Corollary~\ref{odd-dihedral}, with the closed count \eqref{prime-dihedral-count} at $m=2$.
\item For $r=4$ use the rotation restriction $k\in\mathbb Z/4$. The odd values use Theorem~\ref{dihedral-large} as extended above, and the even values use Proposition~\ref{small-eight}.
\item For $r=2$ the cyclic neutral group uses Proposition~\ref{small-eight}. For the elementary abelian neutral group the period-two and period-six rows use Proposition~\ref{four-walls}, the period-three row with zero fixed space uses $\mathcal Q(m)$ as proved after Lemma~\ref{jl}, and the other period-three row uses Theorem~\ref{triality}.
\end{enumerate}
\end{theorem}
\begin{proof}
Corollary~\ref{solvable} and the rooted graph table exhaust the possible solvable types. The neutral dimensions and the presence or absence of a three-dimensional simple distinguish the types in Theorem~\ref{graph}. For $r=4$ the indicators distinguish the four neutral bases, and for $r=2$ their groups distinguish the two pointed bases. Within the elementary abelian base a change of markings conjugates $b$ by the stabilizer of $L$ and raises it to a unit power. Each period is $2,3$ or $6$, and inversion stays within its displayed orbit. Hence the cases are disjoint, and the cited results give the internal equivalence relations.
\end{proof}

\section{The icosahedral branch up to tensor equivalence}\label{sec:icos}
Suppose $\Gamma_X=\tE_8$, so that $\D\simeq\Rep(A_5)$. We realize the two admissible bimodules and compute the scalar orbits under changes of marking.

\smallskip\noindent\emph{The models.}
Put $L=\mathrm{SL}_2(\mathbb F_5)$, the binary icosahedral group. A simple $L$-representation has even or odd parity according to the action of $-I$. Let $\sigma$ denote both the involution of $L$ given by conjugation by
\[
                  J_0=\begin{pmatrix}0&2\\1&0\end{pmatrix}
\]
and its pullback on representations. Indeed $J_0^2=2I$, and $\det J_0=3$ is a nonsquare in $\mathbb F_5$, so the induced automorphism of $A_5=L/\{\pm I\}$ is outer. This involution occurs in the proof of \cite[Theorem~5.3]{BP}, with $p=5$ and nonsquare parameter $\lambda=2$.

For even $m\ge2$, $\epsilon\in\{0,1\}$ and a normalized scalar $3$-cocycle $\eta$ on $C_m$, define $\mathcal I(m,\epsilon,\eta)$ as follows. In degree $i$ take pairs $(V,i)$ where $V\in\Rep(L)$ and $-I$ acts on $V$ by $(-1)^i$. Morphisms in degree $i$ are $L$-intertwiners, morphisms between distinct degrees vanish, and we take finite direct sums across degrees. Set
\[
             (V,i)\otimes(W,j)=(V\otimes\sigma^{\epsilon i}W,i+j).
\]
The associator is the crossed-product associator multiplied by $\eta(i,j,k)$ on homogeneous triples. Parity is preserved by $\sigma$, and $\sigma^m=1$. Thus this defines a fusion category, and changing $\eta$ by a coboundary yields a graded tensor equivalence. Each component has dimension $60$.

\begin{theorem}\label{ico}
Under \eqref{hyp}, the categories of type $\tE_8$ are exactly the $\mathcal I(m,\epsilon,\eta)$. Their tensor-equivalence classes, with no chosen generator or grading identification, are parametrized by
\[
 m\ge2\ \text{even},\qquad \epsilon\in\{0,1\},\qquad
 a\in\mathcal Q(m),
\]
where $a$ is the orbit of $[\eta]\in H^3(C_m,\bbC^\times)\simeq\mathbb Z/m$. At dimension $120$ this branch contributes exactly four classes.
\end{theorem}
\begin{proof}
\emph{The generating component.}
The group $J(\D)$ of invertible classes in the Drinfeld center is trivial. Each such object is determined by a central element of $A_5$ and a linear character, and $A_5$ is centerless and perfect. The Brauer--Picard group of $\D$ is $C_2\times C_2$, by Morita equivalence with $\Vect_{A_5}$ and \cite[Remark~8.2]{NR}.

The regular bimodule and its right twist by $\sigma$ are distinct. Indeed $\sigma$ interchanges the two three-dimensional irreducibles, and $\Simples(\D_{\pt})=1$ makes every inner tensor autoequivalence trivial up to isomorphism. Both bimodules have regular underlying left module. Their simple internal ends have dimensions $1,9,9,16,25$, so neither is admissible. The odd sector $M$ of $\Rep(L)$ is an invertible $\D$-bimodule by the parity grading. It has four simples of dimensions $2,2,4,6$, and is distinct as a left module from the regular one. The right twist of $M$ by $\sigma$ is a fourth bimodule class, distinct from $M$ by cancellation in $\BrPic(\D)$.

In both odd bimodules the defining complex representation $V$ of $L\subset\mathrm{SU}(2)$ has internal end $V\otimes V^*=\one\oplus V_3$, where $V_3$ is the faithful rotation representation of $A_5$. Hence these two bimodules are admissible. They exhaust the possibilities and both have order two, forcing $m$ to be even. In the model with parameter $\epsilon$, the degree-one component is $M$ with right action twisted by $\sigma^\epsilon$. Theorem~\ref{eno} shows that $(V,1)$ generates the model and that its grading is universal. Its rooted graph is $\tE_8$, since its left module and generating object are those of the binary icosahedral realization.

\emph{Extensions with fixed base and grading.}
For either choice of bimodule the untwisted model $\mathcal I(m,\epsilon,1)$ supplies a system of products. Since $J(\D)=1$, this system is unique up to equivalence. The remaining associators differ by scalar $3$-cocycles on $C_m$ by the extension theory recalled after Theorem~\ref{eno}. To check the equivalence relation, fix the grading identification and the restriction of a tensor equivalence to $\D$ up to tensor isomorphism. With the latter restriction identified with the identity, the component functors are bimodule autoequivalences. Their isomorphism classes are parametrized by $J(\D)$ by Section~\ref{sec:extensions}, so we may identify each with the identity. The remaining tensorators give scalars on the product equivalences. Indeed an invertible component identifies its category of bimodule endofunctors with $\mathcal Z(\D)$, taking the identity to the simple unit. Its bimodule natural endomorphisms are therefore scalars. The monoidal functor equation says exactly that the ratio of the two $3$-cocycles is the coboundary of the resulting $2$-cochain. Conversely such a cochain gives an equivalence. Thus for fixed markings the parameter is $[\eta]\in H^3(C_m,\bbC^\times)$.

\emph{Forgetting the markings.}
Universality of the grading implies that any tensor equivalence restricts to a tensor autoequivalence of the base, up to the chosen identifications, and induces a regrading $i\mapsto ui$. Tensor autoequivalences of $\D$ modulo inner ones correspond to invertible bimodules with regular underlying left module. The count above and $\Simples(\D_{\pt})=1$ show that the identity and $\sigma$ represent all base autoequivalences. Their action on $\BrPic(\D)$ is by conjugation and hence is trivial. Regrading sends a generating bimodule class to its $u$th power, which fixes both admissible classes since $u$ is odd.

There is also no translation of the scalar parameter. Both base autoequivalences extend to the untwisted model by their action on $V$, and any regrading extends by $(V,i)\mapsto(V,ui)$ since it preserves parity and the action $\sigma^{\epsilon i}$. Thus these equivalences preserve the chosen origin. Base autoequivalences act trivially on scalars, while regrading acts by pullback. This pullback is multiplication by $u^2$ as in Section~\ref{sec:extensions}. All of these equivalences are realized, giving the stated orbit relation. Finally $\FPdim(\C)=60m$, and at $m=2$ the regrading group is trivial and there are two scalar classes for each $\epsilon$.
\end{proof}

\smallskip\noindent\emph{The dimension-$120$ models.}
When $m=2$ and $\eta=1$, forgetting the redundant parity label identifies $\mathcal I(2,0,1)$ with $\Rep(L)$, the comodule category of the commutative function algebra $\operatorname{Fun}(L)$. The model $\mathcal I(2,1,1)$ is the parity-graded twisting of $\Rep(L)$ by $\sigma$ in the sense of \cite[Sec.~2]{BNY}, by the displayed product rule. Equivalently, it is the category of finite-dimensional comodules over the graded twist of $\operatorname{Fun}(L)$ associated to $J_0$ in \cite[Theorem~5.3]{BP}. More generally the models with trivial scalar cocycle repeat these two $C_2$-graded constructions along $C_m\to C_2$.

\begin{corollary}\label{ico-gt}
Every $\mathcal I(m,\epsilon,\eta)$ is group-theoretical.
\end{corollary}
\begin{proof}
Put $R=\operatorname{Fun}(A_5)$ in the neutral component $\D=\Rep(A_5)$ and take the Morita dual $\Bimod_{\C}(R)$. Since $R$ has degree zero, the degree decomposition of each bimodule is a bimodule decomposition, and tensor product over $R$ respects degrees. Every component occurs, since $R\otimes y\otimes R$ is a nonzero bimodule of degree $i$ for any nonzero $y\in\C_i$. The neutral component is $\Bimod_{\D}(R)\simeq\Vect_{A_5}$. Each component of this faithful grading is therefore an invertible $\Vect_{A_5}$-bimodule category \cite{H}. In the description by subdirect products of $A_5\times A_5$, the two kernels are abelian normal subgroups \cite[Sec.~5]{NR}. Simplicity of $A_5$ makes both kernels trivial, so each bimodule has regular underlying left module. Each component therefore has $60$ simple objects and squared dimensions summing to $60$. They are all invertible. This gives a pointed Morita dual of $\C$.
\end{proof}

\begin{corollary}\label{ico-rings}
For each even $m$, the icosahedral branch in Theorem~\ref{ico} has exactly two based fusion rings. Each ring has precisely $S(m)$ complex categorifications up to tensor equivalence.
\end{corollary}
\begin{proof}
To distinguish the two rings, consider any two-dimensional simple $(W,i)$. Its degree $i$ is odd, and $W$ is one of the two spin representations of dimension two. Both are self-dual and $\sigma$ interchanges them. Indeed for the defining representation $V$, the distinct three-dimensional rotation characters in $VV^*$ and $(\sigma V)(\sigma V)^*$ force $\sigma V\not\simeq V$. For $\epsilon=0$, the square of $(W,i)$ contains the invertible $(\one,2i)$ and a three-dimensional summand. For $\epsilon=1$, its square has underlying representation $W\otimes\sigma W$. This descends to $A_5$ and has no trivial constituent. The nontrivial simple dimensions of $A_5$ are $3,3,4,5$, so this square is simple. These alternatives are invariant under any based-ring isomorphism. For fixed $\epsilon$, twisting by $\eta$ preserves the fusion rules.

Conversely, a based-ring isomorphism transports a two-dimensional generating basis element, its adjoint product, the adjoint based subring, and the rooted graph. Hence every complex categorification of either ring admits a generator satisfying \eqref{hyp} with graph $\tE_8$. Theorem~\ref{ico} gives all its categorifications and identifies exactly the scalar labels in the same square-unit orbit. In particular the total number of icosahedral classes is $2S(m)$.
\end{proof}

\subsection*{Proofs of the main results}
\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{generator-test} gives integrality and cyclicity of $U_{\C}$. By Theorems~\ref{graph} and~\ref{struct}, the connected graph $\Gamma_X$ determines the type of $\D=\C_{\ad}$. Conversely, the type can be recovered from $\D$ alone. A dihedral base has no simple of dimension three, by \eqref{double-coset-dimension}, and its dimension determines $r$. The exceptional bases all have a three-dimensional simple and have pairwise distinct dimensions. Thus the type is unchanged if one replaces $X$ by any other generator satisfying the hypotheses.

Theorem~\ref{eno} identifies the extensions to classify and proves the converse for each extension on the list. By Corollary~\ref{solvable} all these categories are weakly group-theoretical and precisely the icosahedral ones are nonsolvable. Theorems~\ref{complete-solv} and~\ref{ico} give the parameters and all identifications under tensor equivalence in these two cases. Finally, Corollary~\ref{ico-gt} shows that every icosahedral model is group-theoretical.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{counts}]
The four tetrahedral rows of Theorem~\ref{solv-exceptional} contribute respectively $e_2(1+e_3)$, $e_2$, $2e_3$ and $e_2e_3$ copies of $\mathcal Q(m)$. The two octahedral rows contribute $2e_2$ and $e_3(1+e_2)$ copies. The two icosahedral models in Theorem~\ref{ico} each contribute one copy for even $m$. Adding the contributions for each family and using $|\mathcal Q(m)|=S(m)$ gives the three formulas.
\end{proof}

\smallskip\noindent\emph{Computational supplement.}
The accompanying script \texttt{verify\_adjoint.py} uses only the Python standard library. For $m\le120$ it compares the sums of the row counts with Corollary~\ref{counts}, taking the classification of the individual rows as input. It also checks the fusion and indicator calculations in Corollary~\ref{cor:tetra36}, \eqref{prime-dihedral-count} for odd $3\le r\le255$, Table~\ref{tab:small-orbits}, the $m=9$ inflation example, the alternating form in Proposition~\ref{small-eight} and the subgroup orders in Proposition~\ref{four-walls}. For Theorem~\ref{triality} it tests the carry, tensorator and cyclic evaluation identities at $\ell=2,4,8,16$. These finite calculations check the stated formulas. The existence and completeness arguments are given in the proofs above.

\end{document}